\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,geometry,microtype,xcolor,hyperref,fancyhdr}
\definecolor{ink}{RGB}{18,55,78}\definecolor{jade}{RGB}{0,98,102}
\hypersetup{colorlinks=true,linkcolor=jade,citecolor=jade,urlcolor=jade,pdftitle={A conditional obstruction to regularization by transport noise in the three-dimensional Navier--Stokes equations},pdfauthor={TBA}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}\newcommand{\Q}{\mathbb Q}
\newcommand{\Pj}{\mathsf P}\newcommand{\U}{\mathcal U}\newcommand{\K}{\mathcal K}
\newcommand{\dd}{\,\mathrm d}\newcommand{\eps}{\varepsilon}\newcommand{\id}{\mathrm{Id}}
\newcommand{\one}{\mathbf 1}\newcommand{\dist}{\operatorname{dist}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\la}{\langle}\newcommand{\ra}{\rangle}

\newcommand{\Hone}{H^1_\sigma}\newcommand{\Hs}{H^2_\sigma}
\numberwithin{equation}{section}
\newcommand{\sig}{\boldsymbol{\xi}}
\newcommand{\G}{\mathcal G}
\begin{document}
\thispagestyle{plain}
\noindent{\color{jade}\small\textsc{Stochastic partial differential equations \quad / \quad Version 2}}\hfill{\small 31 December 2026}
\par\noindent{\color{ink}\rule{\textwidth}{.7pt}}
\begin{center}
{\LARGE\bfseries\color{ink} A conditional obstruction to regularization\\[3pt] by transport noise in the three-dimensional\\[3pt] Navier--Stokes equations\par}
\vspace{9pt}
{\large TBA}
\end{center}
\begin{abstract}
We assume a deterministic return property for the unforced three-dimensional Navier--Stokes equations on $\mathbb R^3$, which we deduce from Theorem 1.5 and Lemma 7.6 of OpenAI's fifth preprint on robust blowup. On the three-dimensional torus we find a nonempty set of smooth initial velocities, open in the relative $L^4$ topology, for which every fixed projected Stratonovich transport noise in the following class gives positive probability of loss of regularity by time one. The transport fields are deterministic, time independent and divergence free, and their sequence belongs to $C^\alpha_x(\ell^2)$ for some $0<\alpha<1$. This includes rough Kraichnan noise with finite pointwise variance and power-law increments. The noise may be chosen after the initial velocity. For any global weak solution in the energy class, the $L^8_t L^4_x$ norm on this interval is infinite with positive probability. For concentrated data we bound the probability of remaining regular through a time proportional to the squared concentration scale. In the smooth setting we obtain sharper bounds, a conditional negative answer to Ye's question on a uniform frequency threshold, and almost sure finite strong lifetime from every mean-zero $H^1$ datum under three specified additive forcing directions. A one-sided comparison of the critical integrals for concentrated data is independent of the return hypothesis.
\end{abstract}
\paragraph{What is conditional.}
We use a uniform return in the global rescaled $L^4$ norm, stated as \textup{(H)} in Section~\ref{sec:input}. We isolate the exact implication from \cite{profile} there and take its premises as hypotheses. A single singular solution would not provide the required uniformity. The passage to periodic domains and the estimates for stochastic solutions are proved below.

\section{Results}\label{sec:results}
Can transport noise be chosen to keep a given three-dimensional flow regular almost surely? Positive results give high probability of global regularity when the noise can depend on the tolerated probability of failure \cite{Agr,Ye}. The distinction between arbitrarily high probability and probability one is important here. Under \textup{(H)}, there is an open set of data for which \emph{every} fixed noise in the class below leaves a positive probability of failure. This probability can depend on the noise. For background on regularization by noise in fluid equations see \cite{BF}.

The issue for rough transport is that a small spatial increment need not imply any bound on the derivative of the noise. A direct comparison based on a differentiable flow of all the transport fields would miss the example below. We use a flow only for a mollified part. To estimate the rest we control the rescaled gradient at selected times and use the projected It\^o correction in duality.

\subsection{Equation and notion of regularity}
Take $\T^3=\R^3/(2\pi\mathbb Z)^3$ with Lebesgue measure and viscosity one. Velocities are real, mean zero and solenoidal. Write $H^m_\sigma$ for the corresponding inhomogeneous Sobolev space. The Leray projection $\Pj$ fixes constants. Define
\[
 F(u)=\Delta u-\Pj\divg(u\otimes u),\qquad
 A_j u=\Pj((\xi_j\cdot\nabla)u).
\]
We study
\begin{equation}\label{eq:spde}
 \mathrm du=F(u)\dd t+\sum_j A_j u\circ\mathrm dW^j
                    +\sum_k g_k\dd B^k,\qquad u(0)=u_0 .
\end{equation}
The drivers are independent standard real Brownian motions relative to a filtration satisfying the usual conditions. The coefficient fields are deterministic, time independent and divergence free, and the $g_k$ have zero mean. Families can be empty, finite or countable. In the rough transport result we impose
\begin{equation}\label{eq:class}
 \sig=(\xi_j)_{j\ge1}\in C^\alpha(\T^3;\ell^2(\R^3)),\qquad
 0<\alpha<1,\qquad g_k=0\ \text{for all }k.
\end{equation}
The divergence condition is distributional. The norm in \eqref{eq:class} takes the $\ell^2$ norm of each spatial increment before taking the supremum over pairs of points. The smooth results allow additive forcing and impose, for every integer $m\ge0$,
\begin{equation}\label{eq:smooth}
 \sum_j\|\xi_j\|_{C^m}^2+\sum_k\|g_k\|_{C^m}^2<\infty .
\end{equation}

For rough coefficients, the Stratonovich notation in \eqref{eq:spde} is defined by its variational It\^o form. Replace the transport integrals by It\^o integrals and add $\frac12\sum_j A_j^2u$ to the drift. On solenoidal $u,\phi\in H^1$,
\begin{equation}\label{eq:weak}
 \la\textstyle\sum_j A_j^2u,\phi\ra=-\textstyle\sum_j\la A_j u,A_j\phi\ra,\qquad
 \sum_j\|A_j u\|_2^2\le \|\sig\|_{L^\infty_x\ell^2}^2\|\nabla u\|_2^2 .
\end{equation}
Indeed $A_j$ is skew in the $L^2$ pairing by approximation and incompressibility. For a tail starting after index $m$, the $H^{-1}$ norm of the sum is bounded by
$\|\sig\|_{L^\infty_x\ell^2}(\sum_{j>m}\|A_j u\|_2^2)^{1/2}$, which tends to zero. The projection inside $A_j^2$ is retained. For pure transport this is the convention of \cite[Section~5.1.2, (5.2)--(5.5)]{AgrR} with $\mu_j=0$.

\paragraph{Regular segments.}
For a deterministic horizon $T>0$, a regular segment consists of a stopping time $\vartheta\le T$ and a progressively measurable, weakly $L^2$-continuous process $u$, constant after $\vartheta$, satisfying the tested It\^o equation up to and including $\vartheta$. Tests are smooth solenoidal fields. Almost surely we require
\begin{equation}\label{eq:segment}
 \int_0^\vartheta \|u(t)\|_{H^1}^2\dd t+\mathcal J_\vartheta(u)<\infty,\qquad
 \mathcal J_s(u)=\int_0^s\|u(t)\|_4^8\dd t .
\end{equation}
A segment reaches its horizon when $\vartheta=T$. Stopping at arbitrary times lets us apply the same estimate to a maximal local solution and to a weak solution stopped at a level of $\mathcal J$. The exponents in $\mathcal J$ satisfy $2/8+3/4=1$, so this Serrin integral is invariant under parabolic rescaling. We use extended norms outside their domains. For instance, membership in $H^1$ is a Borel condition in $L^2$ by Fourier truncation. Estimates for regular segments are uniform in the stochastic basis and the choice of stopping time.

\subsection{Transport with H\"older coefficients}
For a compactly supported solenoidal $a\in C_c^\infty(\R^3)$ let $a_{r,x}$ be the periodization of $r^{-1}a((\cdot-x)/r)$ on $\T^3$ for small $r>0$. It has zero mean since $a_i(y)=\divg(y_i a(y))$.

\begin{theorem}[Rough transport]\label{th:rough}
Assume \textup{(H)}. There are a field $a\ne0$ as above, a constant $D>0$ and a nonempty relatively $L^4$-open subset $\mathcal O$ of $\Hone$ containing smooth fields, all chosen independently of the noise, with the following properties.
\begin{enumerate}
\item Fix $u_0\in\mathcal O$ and then any noise satisfying \eqref{eq:class}. For $T=1$, every regular segment from $u_0$ satisfies
\[
 \PP\{\vartheta<1\}\ge p(u_0,\sig)>0.
\]
\item For each noise satisfying \eqref{eq:class} there are $C,c,r_*>0$ such that for $u_0=a_{r,x}$, $0<r<r_*$, and $T=Dr^2$, every regular segment satisfies
\begin{equation}\label{eq:quant}
 \PP\{\vartheta=T\}\le C\exp(-c r^{-\alpha/32}).
\end{equation}
The constants are uniform in $x$.
\end{enumerate}
\end{theorem}

\paragraph{Meaning for weak and local strong solutions.}
By a global weak solution in the energy class we mean an adapted solution of the tested equation with paths in $C_w([0,\infty);L^2)\cap L^2_{\rm loc}H^1$. No energy inequality or weak--strong agreement is required for Theorem~\ref{th:rough}. In both parts, the same upper bounds on $\PP\{\vartheta=T\}$ hold for $\PP\{\mathcal J_T(u)<\infty\}$. Indeed take
$\vartheta_k=T\wedge\inf\{t:\mathcal J_t(u)>k\}$.
These are stopping times by monotonicity and right continuity of the filtration. The integral up to each infimum is at most $k$ by continuity from below, even if it becomes infinite immediately afterwards. On $\{\mathcal J_T<\infty\}$ eventually $\vartheta_k=T$. Thus for every such weak solution from $u_0\in\mathcal O$,
\[
 \PP\left\{\int_0^1\|u(t)\|_4^8\dd t=\infty\right\}\ge p(u_0,\sig).
\]
For a local solution with lifetime $\tau_{\rm loc}$ and localizing times increasing to it on which \eqref{eq:segment} holds, the bounds on $\PP\{\vartheta=T\}$ also hold for $\PP\{\tau_{\rm loc}>T\}$. In particular, a maximal solution in this class has positive probability of finite lifetime for data in $\mathcal O$. Weak continuations remain possible.

These assertions apply to the model of Agresti \cite[Assumption~5.1, Definition~5.2 and Proposition~5.3]{AgrR}, which admits global weak solutions. For $H^1$ data one can use the local theory in \cite[Section~5.3.1, (5.20)--(5.23), Steps 1--2]{AgrR} with $(q,p,\kappa)=(2,10,0)$ since $1/10+3/4<1$. The data belong to the trace space $B^{4/5}_{2,10}$. The regularity $C_t B^{4/5}_{2,10}\cap L^{10}_t H^1$ locally before the lifetime suffices. Indeed the trace space embeds into $H^s$ for $3/4<s<4/5$, hence into $L^4$. To change the period to one use $\widehat u(s,y)=2\pi u((2\pi)^2s,2\pi y)$ and Brownian scaling.

\paragraph{A rough Kraichnan example.}
Take one $k$ from each pair $\{\pm k\}\subset\mathbb Z^3\setminus\{0\}$ and an orthonormal basis $e_{k,1},e_{k,2}$ of $k^\perp$. For each $k,i$ take the two modes
\[
 |k|^{-3/2-h}e_{k,i}\cos(k\cdot x),\qquad
 |k|^{-3/2-h}e_{k,i}\sin(k\cdot x),\qquad 0<h<1.
\]
The paired sine and cosine coefficients give a spatially homogeneous, temporally white Kraichnan field of the type in \cite[Section~5, Assumption~5.1]{AgrR}. The total pointwise variance is finite, and
\[
 \|\sig(x+z)-\sig(x)\|_{\ell^2}^2
 \le C\sum_{k\ne0}|k|^{-3-2h}\min(1,|k|^2|z|^2)\le C_h |z|^{2h}.
\]
For $0<|z|\le1$ split the sum at $R=|z|^{-1}$. The low modes contribute at most $C_h |z|^2 R^{2-2h}$ and the remaining ones at most $C_h R^{-2h}$. The sum of squared spatial derivatives is infinite since it is proportional to $\sum_{k\ne0}|k|^{-1-2h}$. More generally an increment variance bounded by $C|z|^{2h}$ with finite pointwise variance gives the spatial bound in \eqref{eq:class} with $\alpha=h$. These examples show why small increments alone cannot justify a differentiable flow for the full noise.

\subsection{Smooth transport and additive forcing}
For \eqref{eq:smooth} we use the maximal strong lifetime $\tau$ in $C_t\Hone\cap L_t^2\Hs$ on compact subintervals. On $\{\tau<\infty\}$ the $L^4$ norm becomes unbounded before $\tau$, as shown below. The smooth setting gives a sharper survival estimate even in the presence of a background velocity and additive noise. The same scaling statements hold at any fixed viscosity $\nu>0$ after changing constants, by taking $v(s)=\nu^{-1}u(s/\nu)$, which replaces $\xi_j,g_k$ by $\nu^{-1/2}\xi_j,\nu^{-3/2}g_k$.

\begin{theorem}[Smooth coefficients and concentrated data]\label{th:main}
Assume hypothesis \textup{(H)} below. There exist a nonzero solenoidal $a\in C_c^\infty(\R^3)$, $\delta>0$ and $D<\infty$, independent of the noises, with the following property. Insert $a_{r,x}=r^{-1}a((\,\cdot-x)/r)$ into the torus for $r$ small. For each fixed choice in \eqref{eq:smooth} and $R<\infty$ there are $r_*,c,C>0$ such that if $u_0=z_0+w_0$ with $z_0\in\Hs$, $\|z_0\|_{H^2}\le R$, $w_0\in\Hone$ and
\[
  r^{1/4}\|w_0-a_{r,x}\|_4<\delta,\qquad 0<r<r_* ,
\]
then
\begin{equation}\label{eq:main}
 \PP_{u_0}(\tau> Dr^2)\le C\exp\left(-\frac{c}{r^2+r\|w_0\|_2^2}\right).
\end{equation}
In particular the bound is $Ce^{-c/r^2}$ for $w_0=a_{r,x}$ and at most $Ce^{-c/\sqrt r}$ throughout the indicated neighborhood, with adjusted constants. Moreover there is a nonempty relatively $L^4$-open set of $\Hone$ initial data independent of the noises on which every fixed choice in \eqref{eq:smooth} gives positive probability of blowup by time one. In particular there is a single smooth $u_\star$, chosen before any noise coefficients, such that
\[
 \text{for every choice in \eqref{eq:smooth}},\qquad
 \PP_{u_\star}(\tau\le1)>0 .
\]
This last lower bound need not be uniform over the coefficients.
\end{theorem}

For $w_0=a_{r,x}$ one has $\|w_0\|_3=\|a\|_3$, $\|w_0\|_2^2=r\|a\|_2^2$ and $\|w_0\|_{H^s}\le C_s r^{1/2-s}$ for $0\le s\le1$, by interpolation. The mean vanishes by integrating $\divg(x_i a)$. Thus arbitrarily small perturbations in $H^s$, $s<1/2$, of any smooth background can force arbitrarily short lifetimes with probability approaching one. For general $w_0$ in the theorem, H\"older gives $\|w_0\|_2^2\le Cr^{-1/2}$.

Taking $z_0=0$, a single fixed noise cannot give a uniform positive probability of global regularity on every critical ball. Agresti \cite[Theorem~4.1]{Agr} chooses transport noise depending on a \emph{subcritical} ball and an error tolerance to obtain global regularity with high probability. The concentrations here have unbounded norm in those subcritical spaces. Indeed, with $s=1-2/p>0$ and $s-3/q>-1$, choose $q_1>3$ with $-3/q_1<s-3/q$. The Besov embedding into $L^{q_1}$ then suffices since $\|a_{r,x}\|_{q_1}=r^{3/q_1-1}\|a\|_{q_1}$. Even on a fixed datum in the common open set, positive failure probability for each noise is consistent with failure probabilities tending to zero as the noise varies.

\paragraph{The frequency threshold on a critical ball.}
On the unit torus, Ye \cite[Theorem~1 and the remark on p.~5]{Ye} proves high-probability global existence in $H^{1/2}$ for each fixed datum with a suitable intensity and sufficiently high frequencies. The intensity can be chosen uniformly on a bounded ball. Ye asks whether the frequency threshold can also be uniform. We use the critical lifetime of \cite[Definition~2.2]{Ye} in the following statement.

\begin{corollary}\label{cor:Ye}
Assume \textup{(H)}. Use Ye's transport fields at any fixed frequency parameter $N$, exponent and intensity as in \cite[(1)--(5)]{Ye}. Write $\tau_N$ for the maximal critical strong lifetime. There is $M_*<\infty$, independent of these choices, such that for all $M\ge M_*$ and all $t>0$,
\[
 \inf_{\substack{v\in C^\infty(\R^3/\mathbb Z^3;\R^3),\ \divg v=0,\\
                 \int v=0,\ \|v\|_{H^{1/2}}\le M}}
       \PP\{\tau_N(v)>t\}=0 .
\]
Thus the proposed uniform threshold fails on sufficiently large balls. Data in the infimum may depend on $N$.
\end{corollary}
We give the proof after the local estimates below. It needs only the quantitative assertion of Theorem~\ref{th:main}. The common open set in that theorem is stronger in a different direction. There the datum can be fixed before choosing the noise.

\subsection{Almost sure loss of regularity with additive forcing}
Let $e_1,e_2,e_3$ be the coordinate vectors, with cyclic indices. A \emph{single-frequency field} is $a\sin(k\cdot x)+b\cos(k\cdot x)$ for a fixed $k\in\mathbb Z^3\setminus\{0\}$ and $a,b\perp k$.
\begin{theorem}[Three additive directions]\label{th:as}
Assume \textup{(H)}. Suppose the span of finitely many $g_k$ contains the following three fields for some $\theta$ with $\sin\theta\cos\theta\ne0$, for instance $\theta=\pi/4$,
\begin{equation}\label{eq:three}
 h_i(x)=e_{i+1}\sin x_i+e_{i+2}\sin(x_i+\theta),
 \qquad i=1,2,3 .
\end{equation}
More generally one may use the generic triple of Lemma~\ref{lem:three}. Another sufficient family consists of the six directions
\begin{equation}\label{eq:six}
 e_{i+1}\cos x_i,\quad e_{i+1}\sin x_i,\qquad i=1,2,3.
\end{equation}
For each fixed noise satisfying any of these span conditions, with arbitrary transport fields as in \eqref{eq:smooth}, there are $c,C>0$ such that
\begin{equation}\label{eq:exp}
 \PP_{u_0}(\tau>t)\le C(1+\|u_0\|_2^2)e^{-ct}
 \qquad (u_0\in\Hone,\ t\ge0).
\end{equation}
For every $T>0$ and every $0\le R<\infty$,
$\inf_{\|u_0\|_{H^1}\le R}\PP_{u_0}(\tau\le T)>0$.
\end{theorem}
In particular, arbitrarily small nonzero amplitudes on the three independent channels suffice, including from $u_0=0$. Constants need not be uniform as amplitudes vanish. In the purely additive case from rest the count three is sharp among single-frequency fields. With at most two such fields the solution is global almost surely, as shown in Section~\ref{sec:as}. The same minimum holds independently of \textup{(H)} for approximate controllability by single-frequency fields. No assertion is made about the minimum for fields combining multiple frequencies. The lifetime in Theorem~\ref{th:as} is the same strong lifetime as in Theorem~\ref{th:main}.

\paragraph{Proof structure.}
Section~\ref{sec:input} deduces \textup{(H)} and proves a return on expanding tori, allowing perturbations whose mass escapes to infinity. Section~\ref{sec:noise} proves the quantitative part of Theorem~\ref{th:main} for smooth coefficients. Section~\ref{sec:step} builds on the comparison estimates there to prove \eqref{eq:quant} for rough transport. The main additional estimate is \eqref{eq:small}, where the rough coefficient error multiplies a bounded gradient integral. Section~\ref{sec:support} gives the common open set for both theorems by following a finite part of a deterministic trajectory. Section~\ref{sec:as} uses controllability \cite{Sh} and energy dissipation to prove \eqref{eq:exp}, in the spirit of conditional recurrence \cite[Section~3.5]{Rom}. Section~\ref{sec:shell} derives a consequence for stationary laws. The comparison in Proposition~\ref{prop:uncond} and the stationary implication in Theorem~\ref{th:shell} are independent of \textup{(H)}.

\subsection{Local theory for the smooth case and the critical lifetime}
In this subsection and in Sections~\ref{sec:noise}, \ref{sec:as} and \ref{sec:shell} we assume \eqref{eq:smooth}.
The It\^o correction is $\frac12\sum_j A_j^2u$. The operators $A_j$ are skew on solenoidal $L^2$. Apply the local variational theorem of Agresti and Veraar \cite[Theorem~3.3]{AV} with triple $\Hs\subset\Hone\subset L^2_\sigma$ and duality induced by $1-\Delta$. In the $H^1$ coercivity calculation the leading transport terms cancel. In fact, for $D_i=\partial_i$, $K_{ij}=[D_i,A_j]=\Pj((D_i\xi_j)\cdot\nabla)$, the remaining terms in
$\langle D_i u,D_i A_j^2u\rangle+\|D_i A_j u\|_2^2$
are
\[
 \langle A_j D_i u,K_{ij}u\rangle+
 \langle D_i u,K_{ij} A_j u\rangle+\|K_{ij}u\|_2^2.
\]
After summation their absolute values are bounded by $\eps\|u\|_{H^2}^2+C_\eps\|u\|_{H^1}^2$. The martingale coefficient in the squared $H^1$ norm has $\ell^2$ norm at most $C(1+\|u\|_{H^1}^2)$. The bilinear drift maps $H^{4/3}\times H^{4/3}$ boundedly to $L^2$ by Sobolev embedding, so in the interpolation scale from $L^2$ to $H^2$ we may take $\beta=2/3$ and growth exponent one. Indeed $H^{4/3}$ embeds in $L^{18}$ and $H^{1/3}$ in $L^{18/7}$, and their product embeds in $L^2$ on the fixed torus. This gives $2\beta\le1+1/2$ in \cite[Assumption~3.1]{AV}. The linear drift and diffusion are bounded respectively from $H^2$ into $L^2$ and $\ell^2(H^1)$ by \eqref{eq:smooth}. The commutator estimates give coercivity after absorption into the Laplacian. In particular \cite[Theorem~3.3, (3.7)]{AV} gives pathwise uniqueness up to the maximal lifetime and
\[
 \PP\left\{\tau<\infty,\quad
 \sup_{t<\tau}\|u(t)\|_{H^1}^2+\int_0^\tau\|u\|_{H^2}^2\dd t<\infty\right\}=0.
\]
We use deterministic-time restarts, including simultaneous restarts of two solutions driven by the same noise. On survival, the solution shifted to that time has the given state as its initial value and independent future Brownian increments. To see the conditional-law assertion, one may condition the joint path law of the stopped solutions and drivers on the past at the restart time. On the canonical path spaces with announcing stops, the Brownian increments retain their usual law and the localized integral equations hold conditionally, by approximation of the stochastic integrals by simple sums. Pathwise uniqueness identifies the conditional solution up to its maximal lifetime. The continuation criterion precludes a shorter maximal branch. We kill the process at $\tau$.

For continuation from an $L^4$ bound, the convection term in the $H^1$ estimate is bounded by
\[
 C\|u\|_4\|\nabla u\|_4\|\Delta u\|_2
 \le \eps\|u\|_{H^2}^2+C_\eps\|u\|_4^8\|u\|_{H^1}^2 .
\]
Stopping at a fixed $L^4$ bound and localizing the initial $H^1$ norm if random, the martingale inequality and Gronwall give finite expected supremum of the squared $H^1$ norm and finite expected integral of the squared $H^2$ norm on each finite stopped interval. Letting the localizers increase proves the stated $L^4$ criterion. In $L^2$ the exact energy balance up to $\tau$ is
\begin{equation}\label{eq:energy}
 \mathrm d\|u\|_2^2+2\|\nabla u\|_2^2\dd t
 =G\dd t+2\sum_k\langle u,g_k\rangle\dd B^k,\qquad
 G=\sum_k\|g_k\|_2^2 .
\end{equation}

\paragraph{Higher regularity.}
For each integer $m\ge2$ the same theorem applies to the triple $H^{m+1}_\sigma,H^m_\sigma,H^{m-1}_\sigma$. The nonlinear drift is locally Lipschitz from $H^m$ into $H^{m-1}$ by the algebra property. In the variational assumption one may therefore use any interpolation index strictly between $1/2$ and $3/4$ with growth exponent one. For $|\alpha|\le m$ the commutator $[\partial^\alpha,A_j]$ maps $H^m$ to $L^2$ with norm at most $C_m\|\xi_j\|_{C^m}$. The same three terms as in the $H^1$ calculation control the uncancelled transport drift, using also $\|A_j u\|_{H^m}\le C_m\|\xi_j\|_{C^m}\|u\|_{H^{m+1}}$. Using equivalent derivative norms and
$\|u\otimes u\|_{H^m}\le C_m\|u\|_\infty\|u\|_{H^m}$ gives
\begin{align}
 \mathrm d\|u\|_{H^m}^2+c_m\|u\|_{H^{m+1}}^2\dd t
 &\le C_m(1+\|u\|_\infty^2)(1+\|u\|_{H^m}^2)\dd t+\mathrm dM_m,\notag\\
 \mathrm d[M_m]_t&\le C_m(1+\|u\|_{H^m}^2)^2\dd t .\label{eq:hm}
\end{align}
Higher regularity persists throughout the $H^1$ lifetime. Indeed $\int\|u\|_\infty^2\dd t$ is finite on its compact subintervals by $H^2\hookrightarrow L^\infty$. Apply the integrating factor for the drift coefficient in \eqref{eq:hm}, localize this integral and the initial norm, and take expectations up to the first crossing of level $N$ by the squared norm. The resulting bound independent of $N$ excludes an unbounded supremum and an infinite dissipation integral before the $H^1$ lifetime. Uniqueness identifies the solutions. Starting in $H^1$, almost surely $u$ is smooth in space at positive times before $\tau$. Indeed $u\in L^2_{\rm loc}H^2$ gives a dense countable choice of deterministic positive times at which $u$ is in $H^2$ almost surely on survival, by Fubini. Restart there, and iterate the same argument for each higher $m$ on intervals away from zero.

\begin{proof}[Proof of Corollary~\ref{cor:Ye} from Theorem~\ref{th:main}]
For fixed $N$ the transport fields in \cite[(4)]{Ye} form a finite smooth family. Include the square root of the intensity in each coefficient. To change the period from one to $2\pi$, use $\lambda=(2\pi)^{-1}$ and $\widetilde u(s,y)=\lambda u(\lambda^2s,\lambda y)$. The new Brownian motions are $\lambda^{-1}W_{\lambda^2s}$ and the transport fields are evaluated at $\lambda y$. A concentration of length $r$ then has length $r/\lambda$. Thus Theorem~\ref{th:main} applies equally on the unit torus with adjusted constants.

We check the lifetime. For smooth initial data the $H^1$ solution is a critical solution up to its lifetime. By uniqueness \cite[Theorem~3.1]{Ye} it coincides with the critical solution up to that time. Conversely, on any compact interval $[0,t]$ in the critical lifetime, interpolation and $H^{9/10}\hookrightarrow L^5$ yield
\[
 \int_0^t\|u\|_5^5\dd s\le C\sup_{s\le t}\|u(s)\|_{H^{1/2}}^3
                                  \int_0^t\|u\|_{H^{3/2}}^2\dd s<\infty .
\]
The convection term in the $H^1$ estimate is bounded by
\[
 C\|u\|_5\|\nabla u\|_{10/3}\|\Delta u\|_2
 \le\eps\|u\|_{H^2}^2+C_\eps\|u\|_5^5\|u\|_{H^1}^2 .
\]
The integrating-factor argument for \eqref{eq:hm}, now using the coefficient $C(1+\|u\|_5^5)$, rules out an earlier $H^1$ explosion. More explicitly one stops at integral level $K$ of that coefficient, at squared $H^1$ level $J$ and at strong localizers. The weighted energy bound gives a crossing probability at most $C_{K,t,u_0}/J$ and bounds the expected stopped dissipation independently of $J$. Removing the localizers and then the levels gives the assertion by the continuation criterion. A countable choice of rational endpoints separates any two different lifetimes.

On the unit torus set $v_r=a_{r,x}$ for the $a$ in Theorem~\ref{th:main}. For small $r\le1$,
\[
 \|v_r\|_{H^{1/2}}^2\le\|v_r\|_2\|v_r\|_{H^1}
 =\|a\|_2\big(r^2\|a\|_2^2+\|\nabla a\|_2^2\big)^{1/2}
 \le M_*^2,\qquad M_*^2=\|a\|_2\|a\|_{H^1}.
\]
Take $r\downarrow0$ at fixed $N$, with $Dr^2<t$. Theorem~\ref{th:main} gives $\PP\{\tau_N(v_r)>t\}\le Ce^{-c/r^2}\to0$. There is no interchange of the high-frequency and small-scale limits.
\end{proof}

\section{A deterministic return at smaller scale}\label{sec:input}

Write $S_t$ for the deterministic unforced whole-space mild flow at viscosity one. Let $Q_L=[-L/2,L/2)^3$, let $\T_L^3$ have period $L$, and write $E_L$ for restriction to $Q_L$, then periodic interpretation. To view a periodic field on the whole space for a norm comparison, extend its restriction to $Q_L$ by zero. Such an extension need not be solenoidal at the faces. Use $D_\lambda f(y)=\lambda f(\lambda y)$, so that $\|D_\lambda f\|_4=\lambda^{1/4}\|f\|_4$, with the period divided by $\lambda$ when applicable.

\paragraph{Hypothesis (H).}
There is a nonempty compact $\K\subset L^4_\sigma(\R^3)$ with $0\notin\K$, and numbers $d_0,C_0,\gamma,r_0>0$, with the following property. For each solenoidal $f$ with $\dist_4(f,\K)<d_0$ there are $T\in[1/3,2/3]$ and $|z|\le1$ such that $S_t f$ exists for $0\le t<T$ and
\begin{equation}\label{eq:H}
 \dist_4\big(\ell(S_{T-\ell^2/2}f)(z+\ell\,\cdot),\K\big)
 \le C_0\ell^\gamma,\qquad 0<\ell\le r_0 .
\end{equation}
Here $0<r_0\le 1/2$. The argument requires only a common error bound tending to zero.

\subsection*{The deterministic input from the fifth preprint}

Here we work conditionally on the cited statements in the 28 December 2026 version of \cite{profile}. We give the portions used, in our notation, and derive \textup{(H)} separately. All equation and page numbers in this subsection referring to the source use that version.

\paragraph{The class.}
Use $E=L^4_\sigma(\R^3)$ and $H=H^3_\sigma(\R^3)$ as on p.~3 of \cite{profile}. In (1.6) there the states $W(s)=D_{e^{-s}}v(-e^{-2s}/2)$ of a nonzero ancient mild solution satisfy $W(s+D)=Q_0\cdot W(s)$ for some $D>0$ and $Q_0\in SO(3)$, where $(Q\cdot w)(x)=Qw(Q^{-1}x)$. The pose set
\[
 P=\{Q\cdot W(a):Q\in O(3),\ 0\le a\le D\}
\]
is compact in $E$, contains no zero and is invariant under the scale-time flow $F_s$ on this orbit. The metric $d_P(Y,Y')=\sup_s\|F_sY-F_sY'\|_4$ induces the same topology \cite[p.~23, (7.2)]{profile}. Here $F_s$ is the notation of \cite{profile} for the scale-time flow, distinct from the drift $F$ in \eqref{eq:spde}.

\paragraph{Selecting the class.}
Theorem~1.5 of \cite[p.~4]{profile} supplies moving returning classes of transverse rank four. Fix one. In the notation of \cite[(1.8)]{profile} the counts are $N_+=4$ and $N=8$, the pose dimension is $b_{\rm pose}=4$, and hence
\[
 q=N-4-b_{\rm pose}=0 .
\]
The openness of the basin in that theorem concerns $H$. Lemma~7.6 supplies the $E$ neighborhood needed here.

\paragraph{Uniform fit.}
Write $\tau_z w=w(\cdot-z)$. The reference slice and the fitted observation of \cite[pp.~22--23, 27, (7.1), (7.3) and Section~7.5]{profile} are
\[
 A_1(T,z,Y)=\tau_zD_{1/r}F_{-\log r}Y,\quad r=\sqrt{2T},
 \qquad X_s(f;T,z)=D_\ell\tau_{-z}S_{T-\ell^2/2}f,\quad \ell=e^{-s}.
\]
For $q=0$, Lemma~7.6 of \cite[p.~28]{profile} gives the following implication. Fix a compact subset of $(0,\infty)\times\R^3\times P$ and $\varepsilon>0$. There is a single $\delta>0$ for its reference settings $(T,z,Y)$. If $f\in E$ and $\|f-A_1(T,z,Y)\|_4<\delta$, there are fitted settings $(T_f,z_f,Y_f)$ with
\[
 |T_f-T|+|z_f-z|+d_P(Y_f,Y)<\varepsilon .
\]
The mild solution exists on $[0,T_f)$ and
\[
 \|X_s(f;T_f,z_f)-F_sY_f\|_4\le C e^{-\gamma s}
 \quad(s\ge s_0)
\]
with common $C,\gamma,s_0$ at the fitted settings. We use only this implication. The reference slices need not have finite energy.

\paragraph{Deduction of \textup{(H)}.}
Choose the compact reference set $\{1/2\}\times\{0\}\times P$ and $\varepsilon=1/6$. Here $r=1$, so $A_1(1/2,0,Y)=Y$. Take $\K=P$, $d_0=\delta$ and $C_0=C$. The fitted parameters obey $1/3<T_f<2/3$ and $|z_f|<1/6$. For $0<\ell\le r_0=\min(1/2,e^{-s_0})$ the observation time is nonnegative. Since $F_{-\log\ell}Y_f\in P$, the preceding estimate gives exactly \eqref{eq:H}. This ends the use of \cite{profile}. In particular, no estimate for stochastic perturbations or for periodic solutions is being attributed to that source. All subsequent returns are constructed from \textup{(H)}.

\subsection*{Concentrating states on the torus}

For $x\in\T^3$ put
\[
 \mathcal R_{r,x}u(y)=r u(x+ry),\quad L=2\pi/r,\qquad
 \U_r(b)=\{u\in\Hone:\inf_{x\in\T^3,\,Y\in\K}
          \|\mathcal R_{r,x}u-E_L Y\|_4<b\}.
\]
These sets are $L^4$-open relative to $\Hone$. For a fixed small $b$ and all large $L$, uniform tightness of $|Y|^4$ gives
\begin{equation}\label{eq:size}
 c_0\le r^{1/4}\|u\|_4\le C_1\qquad(u\in\U_r(b)).
\end{equation}
A solenoidal compactly supported smooth approximation to any one $Y\in\K$ thus supplies a test datum for every small $r$. For the density assertion first approximate $Y$ in $L^4$ by a smooth compactly supported $g$ and project on $\R^3$. The projection is bounded on $L^4$, and $\Pj g=\operatorname{curl}A$ with $A=(-\Delta)^{-1}\operatorname{curl}g$. Since $A(x)=O(|x|^{-2})$ at infinity, the curl of $A$ times a standard expanding cutoff, with the cutoff taken inside the curl, converges to $\Pj g$ in $L^4$. Indeed $\operatorname{curl}(\chi_R A)=\chi_R\Pj g+\nabla\chi_R\times A$ and the last term has norm $O(R^{-9/4})$.

\begin{lemma}[Return on large tori]\label{lem:tor}
Under \textup{(H)} there are $b>0$, $0<\rho<1/4$, $l>0$, $M<\infty$ and $L_0$ such that the following holds for $L\ge L_0$. Suppose the solenoidal $f_L$ on $\T_L^3$ satisfies
$\|f_L-E_LY\|_4<b$ for some $Y\in\K$. Its deterministic solution $v_L$ exists through a closed interval $I\subset[1/5,4/5]$ of length $l$ such that, with $S=\max I$,
\[
 \sup_{0\le s\le S}\|v_L(s)\|_4\le M,\qquad
 \inf_{z\in\T_L^3,\,Y'\in\K}
 \|\rho v_L(s,z+\rho\,\cdot)-E_{L/\rho}Y'\|_4<b/4
 \quad(s\in I).
\]
\end{lemma}

\begin{proof}
We first give the analytic facts used to pass to expanding periods. Write $P_L(t)=e^{t\Delta}$ and $\mathcal B_L(u,v)$ for the time convolution of $-\exp(t\Delta)\Pj\divg$ with $u\otimes v$. For $0<t\le1$ and $L\ge2\pi$,
\begin{equation}\label{eq:heat}
 \|P_L(t)\|_{4\to4}\le1,\qquad
 \|\exp(t\Delta)\Pj\divg\|_{2\to4}\le C t^{-7/8}.
\end{equation}
Indeed the Euclidean kernel of the second operator is bounded by
$C(\sqrt t+|x|)^{-4}$, by differentiating the heat kernel once and integrating its third derivatives from $t$ to infinity for the projection term. Periodize this kernel. The noncentral copies on $Q_L$ have sum bounded by $CL^{-4}$, so the $L^{4/3}$ kernel bound is uniform. These estimates also hold in the whole space. The integral of the time singularity over $(0,h)$ is $8h^{1/8}$. Hence contraction on a ball in $C([0,h];L^4)$ gives a common local existence time on bounded initial sets, as well as continuation at a bounded $L^4$ norm. Here $\mathcal B_L$ uses the Leray projection at period $L$.

For any fixed $L^4$ input the heat evolutions of the restrictions converge to the whole-space evolution in $L^4$ under the zero-extension comparison, uniformly on $[0,1]$. The analogous assertion holds for the bilinear convolution of two continuous $L^4$ paths restricted to $Q_L$. To see this first use compactly supported inputs. The heat kernel copies have Gaussian tails. For the bilinear term, the copies away from the central cell contribute $O(L^{-4+3/4})$ in $L^4$ for fixed support and bounded $L^1$ product. The exterior of $Q_L$ contributes a vanishing tail by compactness of the limiting path. Approximate the original inputs uniformly, using \eqref{eq:heat} to control the errors. The same proof applies on shorter intervals. We use the mild stability consequence that a bounded continuous approximate solution with vanishing uniform $L^4$ residual and matching initial values up to $o(1)$ is $o(1)$ from the exact solution throughout the interval. Indeed on a time segment of length $h$ the bilinear norm is at most $Ch^{1/8}$. In the difference equation take $h$ small in terms of the common bound, absorb the terms on that segment by a continuity argument, and bound the integral on earlier segments by their already controlled error times a fixed constant. This gives continuation by finitely many steps. The approximate path need not be solenoidal.

Choose $0<b<d_0/2$ small enough for \eqref{eq:size} and for data of norm $\le 3b$ to yield a mild solution of norm $\le6b$ up to time one by \eqref{eq:heat}. Choose $\rho$ so small that $6b\rho^{1/4}<b/16$, $2\rho<r_0$, and $2C_0(2\rho)^\gamma<b/32$. Given any solenoidal $f$ at distance at most $b$ from $\K$, take $T,z$ from (H). On an interval $I$ of common positive length about $T-\rho^2/2$ the rescaling at \emph{fixed} length $\rho$ lies within $b/16$ of $\K$ in the whole space. Indeed for $s$ in the interval use $\ell=\sqrt{2(T-s)}$ in \eqref{eq:H}, then apply $D_{\rho/\ell}$. Choose $0<\omega_0<1/2$ so that $\sup_{Y\in\K}\|D_{\rho/\ell}Y-Y\|_4<b/32$ whenever $|\ell/\rho-1|\le\omega_0$, by uniform continuity on the compact set. The interval defined by $(1-\omega_0)\rho\le\ell\le(1+\omega_0)\rho$ has length $2\omega_0\rho^2$ and lies in $[1/5,4/5]$ for our small $\rho$. Its right endpoint is strictly less than $T$.

Suppose the conclusion fails with arbitrarily large $L$ and bounds $M$ tending to infinity. Take a sequence of such failures, writing $L$ for its periods. By weak compactness the zero extensions of $f_L$ converge along a subsequence weakly in $L^4$ to $f$, and the corresponding $Y_L$ converge strongly to $Y\in\K$. Testing on compact sets gives $\divg f=0$ and $\|f-Y\|_4\le b$. Let $v=S_\cdot f$ on $[0,S]$ with the interval just chosen for $f$. Put
\[
 h_L=f_L-\Pj_L E_L f .
\]
Here $\Pj_L$ is the periodic Leray projection. We have $\|\Pj_LE_L f-E_L f\|_4\to0$ by approximation by compactly supported solenoidal fields and uniform $L^4$ boundedness of the periodic Riesz transforms by dilation. Thus $h_L\rightharpoonup0$ under zero extension, and $\|h_L\|_4\le 3b$ eventually.

Let $w_L$ solve the deterministic equation from $h_L$. We claim $w_L(s)\to0$ in local $L^4$ at every $s>0$. The heat term tends to zero locally uniformly at fixed positive time by weak convergence, Gaussian tails and compactness in $L^{4/3}$ of the kernel translates on compact sets. For each successive Picard iterate the product tends to zero in local $L^2$ at positive times. At a fixed positive time lag the part of the kernel from outside a large ball to a fixed ball is uniformly small by its $L^2$ tail and the global $L^2$ bound of the product. The bound $Ct^{-7/8}$ in \eqref{eq:heat} permits integration in time. Finally the Picard convergence is uniform in $L$. This proves the claim.

Consequently $\|(E_L v(s))\otimes w_L(s)\|_2\to0$ for every $s>0$ by truncation, with a uniform bound. The same conclusion holds for the reversed tensor product. The cross convolutions tend to zero uniformly in $s$, by separating lags below $\eta$ at cost $O(\eta^{1/8})$ and applying dominated convergence to the rest. The preceding consistency and stability now give
\[
 \sup_{s\le S}\|v_L(s)-E_L v(s)-w_L(s)\|_4\longrightarrow0 .
\]
In particular the norm is bounded along this subsequence. For clarity the approximation used here is $a_L=E_L v+w_L$. Its mild residual $a_L-P_L(\cdot)f_L-\mathcal B_L(a_L,a_L)$ consists of the heat and bilinear restriction errors for $v$, the initial projection error propagated by $P_L$, and the two cross convolutions. Each tends to zero in $C_t L^4$. The term $w_L$ costs at most $6b\rho^{1/4}$ after the next rescaling. Recentering the restricted whole-space path at the fixed bounded $z$ introduces only a vanishing tail near the faces, uniformly by compactness of $v([0,S])$. Thus the desired bound holds with room to spare, contradicting the chosen failures.
\end{proof}

We will also need a geometric observation. Suppose $X$ is a volume-preserving diffeomorphism on $\T_L^3$, isotopic to the identity, and $X_*v$ denotes the vector field with
$(X_*v)(X(y))=DX(y)v(y)$. If the last estimate of Lemma~\ref{lem:tor} holds for $v$, then it holds for $X_*v$ with $b/4$ replaced by $b/2$ whenever
\begin{equation}\label{eq:smallX}
 \|DX-\id\|_\infty<\eta_0,\qquad L\ge L_0 ,
\end{equation}
after fixing a sufficiently small $\eta_0$ and increasing $L_0$. Indeed use center $X(z)$ in the next coordinates. The induced map
$y\mapsto [X(z+\rho y)-X(z)]/\rho$ fixes zero on a lift and has derivative within $\eta_0$ of the identity. Push-forward costs at most $1+\eta_0$ in $L^4$. Its change of any $E_{L/\rho}Y'$ in $L^4$ is uniformly small by approximation of $\K$ by a finite net of compactly supported smooth fields. On their supports the displacement is at most $\eta_0|y|$, and the supports and their images stay within a common cell. The inverse also has displacement $O(\eta_0|y|)$ on this fixed support. Thus no bound on the absolute displacement of $X$ is needed.

\section{A quantitative estimate for smooth coefficients}\label{sec:noise}

We couple the solution $u$ from $z_0+w_0$ to a solution $z$ of exactly the same equation driven by the same Brownian motions from $z_0$. Write $w=u-z$. This removes the entire additive forcing from the difference. Fix $B>1$ and stop the background at
$\beta=\inf\{t:\|z(t)\|_{H^2}\ge B\}$.
The continuation argument above guarantees existence up to this stop. For $\|z_0\|_{H^2}\le B-1$, \eqref{eq:hm} with $m=2$ implies, for small $t$,
\begin{equation}\label{eq:background}
 \PP(\beta\le t)\le C_B\exp(-c_B/t).
\end{equation}
Indeed the upper drift and the quadratic variation rate are bounded before the stop. We repeatedly use the exponential martingale inequality
$\PP(\sup_{s\le t}M_s\ge a)\le\exp(-a^2/(2v))$
for a continuous local martingale starting at zero stopped with bracket at most $v$. Up to $\tau\wedge\beta$, integration by parts in the difference equation and skewness of transport give
\begin{equation}\label{eq:diffen}
 \mathrm d\|w\|_2^2+\|\nabla w\|_2^2\dd t
 \le C\|z\|_\infty^2\|w\|_2^2\dd t\le C_B\|w\|_2^2\dd t.
\end{equation}

For \eqref{eq:diffen}, the terms with $\nabla w$ advected by $z$ or $w$ integrate to zero, and the term with $\nabla z$ can be integrated onto $w$, at cost $2\|z\|_\infty\|w\|_2\|\nabla w\|_2$. The noise coefficient in the scalar energy vanishes, and the linear It\^o correction cancels the quadratic variation, exactly as in \eqref{eq:energy}.

\begin{proposition}[An estimate for one return]\label{prop:step}
Assume \textup{(H)}. Fix \eqref{eq:smooth} and $B$. From any $w_0\in\U_r(b)$ and $\|z_0\|_{H^2}<B$, for all sufficiently small $r$, there is a deterministic interval $I\subset[1/5,4/5]$ of length $l$ with $S=\max I$ such that
\begin{align}
 &\PP\{\tau\wedge\beta>r^2 S,\ w(r^2s)\notin\U_{\rho r}(b)
                    \text{ for all }s\in I\}\notag\\
 &\hspace{30mm}\le C\exp\left(-\frac{c}{r^2+r\|w_0\|_2^2}\right).
 \label{eq:step}
\end{align}
Constants are uniform over these initial states.
\end{proposition}

\begin{proof}
Fix a center $x$ of an admissible representation of $w_0$. In variables $s=t/r^2$ and $y=(\cdot-x)/r$ write $U(s)=\mathcal R_{r,x} w(r^2s)$, $Z(s)=\mathcal R_{r,x} z(r^2s)$. Using rescaled Brownian motions, the equation for $U$ on $\T_L^3$ is
\begin{align}
 \mathrm dU&=[F(U)-\Pj\divg(U\otimes Z+Z\otimes U)]\dd s
                 +\sum_j A_j U\circ\mathrm dW_s^j,\notag\\
 A_j f&=\Pj((b_j\cdot\nabla)f),\qquad b_j(y)=\xi_j(x+ry).
 \label{eq:scaled}
\end{align}
Here the rescaled Brownian motions are $r^{-1}W^j_{r^2s}$. Indeed $r^2\nabla_x w=\nabla_y U$, and $r^2$ is the product of the velocity and Brownian scaling factors in the equation for $U$. The multiplier of $\Pj$ is unchanged by this dilation. Thus the transport has order one, whereas $\sum_j\|\nabla b_j\|_\infty^2\le Cr^2$. The background satisfies $\|Z\|_\infty\le C_B r$ up to its stop.

Let $v$ be the unforced deterministic solution on this torus with the same initial value as $U$. Take $I,S,M$ from Lemma~\ref{lem:tor}. Set
$N=1+\|U(0)\|_2^2=1+r^{-1}\|w_0\|_2^2$.
By \eqref{eq:size}, H\"older and the deterministic energy identity,
\begin{equation}\label{eq:v}
 N\le C r^{-3/2},\qquad \sup_{s\le S}\|v(s)\|_4\le M,\qquad
 \sup_{s\le S}\|v(s)\|_2^2+\int_0^S\|\nabla v(s)\|_2^2\dd s\le 2N.
\end{equation}
The mild $L^4$ bound gives strong regularity from our $H^1$ data. By \eqref{eq:diffen}, $\|U(s)\|_2^2\le C_B N$ before the stops for $s\le S$.

\paragraph{The moving comparison field.}
Let $X_s$ be the volume-preserving Stratonovich flow
\[
 \mathrm dX_s(y)=-\sum_j b_j(X_s(y))\circ\mathrm dW_s^j,\qquad X_0(y)=y .
\]
Set $e_s=\|DX_s-\id\|_\infty+\|D^2X_s\|_\infty$. For $0<\eta\le\eta_0<1/4$ we have
\begin{equation}\label{eq:flow}
 \PP\{\sup_{s\le1}e_s\ge\eta\}\le C\exp(-c\eta^2/r^2).
\end{equation}
Indeed $X_s$ is obtained by conjugating the physical flow $\Phi$ over $[0,r^2]$ by the affine change of coordinates. On a lift $X_s(y)=(\Phi_{r^2s}(x+ry)-x)/r$. The first derivative is unchanged and the second acquires a factor $r$. On the fixed torus consider the periodic displacement $\Psi_t=\Phi_t-\id$ of the lift. Its It\^o coefficients are $-\xi_j(\id+\Psi)$ and $\frac12\sum_j(D\xi_j\,\xi_j)(\id+\Psi)$. They have bounded $\ell^2(H^4)$ and $H^4$ norms, respectively, for $\|\Psi\|_{H^4}\le1$, by \eqref{eq:smooth} and Sobolev multiplication. The usual smooth flow construction \cite{Kun} also follows locally by solving this $H^4$ equation with locally Lipschitz coefficients and identifying pointwise solutions. Spatial differentiation and the Stratonovich formula for the determinant give unit Jacobian. The maps have degree one and hence are diffeomorphisms. For the global flow, restart the displacement at the identity at each exit from its unit $H^4$ ball and compose the maps. The successive restart durations, capped at one, are strictly positive and identically distributed with independent increments of the drivers on the successive intervals. Their sum is almost surely infinite. All series in this construction converge locally by the square sums in \eqref{eq:smooth}.

Stop $\|\Psi\|_{H^4}$ at level $a\le1$. Its square then has upper drift bounded by $C$ and bracket rate bounded by $Ca^2$. For $a^2\ge2Cr^2$ the martingale bound gives probability at most $\exp(-c a^2/r^2)$ of hitting this level by $r^2$. Take $a$ a sufficiently small fixed multiple of $\eta$ and use $H^4\hookrightarrow C^2$. Increasing the prefactor covers smaller $a^2/r^2$. This proves \eqref{eq:flow}. Take
\[
 \eta=\varepsilon_0/\sqrt N,\qquad
 \kappa=\inf\{s:e_s\ge\eta\},
\]
where $0<\varepsilon_0\le\eta_0$ will be fixed independently of the initial condition.

Define $V=(X_s)_*v(s)$ and, on this torus, write
\[
 A_j f=\Pj((b_j\cdot\nabla)f),\qquad
 C_j f=(b_j\cdot\nabla)f-(f\cdot\nabla)b_j,\qquad R_j=A_j-C_j .
\]
The mean of $V$ vanishes since $\int (DX_s-\id)v=0$ by incompressibility and periodicity of $X_s-\id$. The pairing of $V$ with $\nabla\phi$ is that of $v$ with $\nabla(\phi\circ X_s)$, so $V$ is solenoidal. If $f$ is solenoidal then $\divg C_j f=0$ since $b_j$ is also solenoidal. Thus $C_j f=\Pj C_j f$. In particular
\begin{equation}\label{eq:R}
 R_j f=\Pj((f\cdot\nabla)b_j),\qquad
 \sum_j\|R_j f\|_2^2\le Cr^2\|f\|_2^2 .
\end{equation}
The chain rule, applied to $V(s,X_s)=DX_s\,v(s)$, gives
\begin{equation}\label{eq:V}
 \mathrm d V=(F(V)+E_s)\dd s+\sum_j C_j V\circ\mathrm dW_s^j,
 \qquad E_s=(X_s)_*F(v)-F(V).
\end{equation}
For a weak verification test against a smooth $\phi$ and differentiate $\int v(s,y)\cdot DX_s(y)^\top\phi(X_s(y))\dd y$. In its $j$th Stratonovich coefficient the test field is replaced by
\[
 C_j^*\phi=-(b_j\cdot\nabla)\phi-(Db_j)^\top\phi .
\]
Repeating this computation with $C_j^*\phi$ gives the It\^o correction $\tfrac12\sum_j C_j^2 V$. The computation is valid for strong $v$ by integration against the deterministic time derivative and localization of the flow. On each stopped interval where $V\in L^2_sH^1$, the diffusion belongs to $\ell^2(L^2)$ in space and the correction converges in $H^{-1}$ for almost every time by \eqref{eq:smooth}. This also permits the variational It\^o formula for the difference in $L^2$.

\paragraph{Error in the deterministic equation.}
For $s\le S\wedge\kappa$ we claim
\begin{equation}\label{eq:drift}
 |\langle E_s,\phi\rangle|
 \le C e_s(\|v\|_{H^1}+\|v\|_4^2)\|\phi\|_{H^1}
 \quad(\divg\phi=0).
\end{equation}
Write $J=DX_s$ and $\psi=\phi\circ X_s$. In the first term of $E_s$, $F(v)$ is tested against $J^\top\psi$, whose gradient differs from $(\nabla\phi)\circ X_s$ in $L^2$ by at most $Ce_s\|\phi\|_{H^1}$. Indeed the two types of terms are $(\partial J)^\top\psi$ and $J^\top((\nabla\phi)\circ X_s)J$. Taking the trace gives the same bound on the divergence of $J^\top\psi$. The pressure of $v$ has $L^2$ norm at most $C\|v\|_4^2$ by the Fourier multiplier formula, with a period-independent constant. The pressure of $V$ pairs to zero. For the other two terms use
\[
 (\nabla V)\circ X_s=\nabla(Jv)J^{-1},\qquad
 (V\otimes V)\circ X_s=(Jv)\otimes(Jv).
\]
These differ from $\nabla v$ and $v\otimes v$ in $L^2$ by at most $Ce_s\|v\|_{H^1}$ and $Ce_s\|v\|_4^2$, respectively. Integration by parts and unit Jacobian give \eqref{eq:drift}. Also $\|V\|_4\le 2M$ and $\|V\|_{H^1}\le C\|v\|_{H^1}$.

\paragraph{Relative energy.}
Put $h=U-V$. We use the elementary inequality, valid uniformly for $L\ge2\pi$,
\begin{equation}\label{eq:re}
 2\langle h,F(V+h)-F(V)\rangle
 \le -\tfrac32\|\nabla h\|_2^2+C(1+\|V\|_4^8)\|h\|_2^2 .
\end{equation}
Indeed the remaining nonlinear integral is bounded by $2\|V\|_4\|h\|_4\|\nabla h\|_2$ after cancellation and integration by parts. Use
$\|h\|_6\le C(\|\nabla h\|_2+L^{-1}\|h\|_2)$ and interpolation.

In $\mathrm d\|h\|_2^2$ the transport contribution to the drift for index $j$ is exactly
\begin{align*}
 &\langle h,A_j^2U-C_j^2 V\rangle+\|A_j h+R_jV\|_2^2 \\
 &\hspace{12mm}=\langle A_j h,R_jV\rangle+
       \langle h,R_j C_jV\rangle+\|R_jV\|_2^2 .
\end{align*}
Indeed $A_j^2-C_j^2=A_jR_j+R_j C_j$. The identity follows by moving $A_j$ off $R_j V$ and canceling $\langle h,A_j^2h\rangle$ against $\|A_jh\|_2^2$. Only $A_j$ is used as a skew operator. The identity extends from smooth $h,V$ by continuity of the dual pairings on $H^1$. The estimates
\[
 \sum_j\|A_jh\|_2^2\le C\|\nabla h\|_2^2,\qquad
 \sum_j\|R_j C_jV\|_2\le Cr\|V\|_{H^1}
\]
follow from $\|R_j\|_{L^2_\sigma\to L^2}\le r\|\nabla\xi_j\|_\infty$ and Cauchy--Schwarz in $j$. Thus the summed drift is bounded above by
\[
 \tfrac14\|\nabla h\|_2^2+C\|h\|_2^2+Cr^2\|V\|_{H^1}^2 .
\]
The background term pairs with $h$ at cost at most
$\frac14\|\nabla h\|_2^2+C_B r^2 N$.
By \eqref{eq:drift} and \eqref{eq:re}, up to $\sigma=S\wedge\kappa\wedge((\tau\wedge\beta)/r^2)$,
\begin{align*}
 \mathrm d\|h\|_2^2+c_1\|h\|_{H^1}^2\dd s
 &\le C_2\|h\|_2^2\dd s+f_s\dd s+\mathrm dM_s,\\
 f_s&=C_3\big[(\eta^2+r^2)(\|v\|_{H^1}^2+\|v\|_4^4)+r^2 N\big],\\
 \mathrm dM_s&=2\sum_j\langle h,R_jV\rangle\dd W_s^j,\qquad
 \mathrm d[M]_s\le C_4\,r^2 N\|h\|_2^2\dd s .
\end{align*}
The martingale identity uses $\langle h,A_jh\rangle=0$. By \eqref{eq:v},
$\int_0^S f_s\dd s\le C(\varepsilon_0^2+r^2 N)$, and $r^2N\le C\sqrt r$.

With $h(0)=0$, multiply by $\exp(-C_2s)$. Up to $\sigma$, the process
\[
 H_s=e^{-C_2s}\|h(s)\|_2^2+
 c_1\int_0^s e^{-C_2q}\|h(q)\|_{H^1}^2\dd q
\]
is bounded above by $C(\varepsilon_0^2+r^2N)+\int_0^s e^{-C_2q}\dd M_q$. Stop when $H_s$ reaches a fixed small $d>0$. The weighted martingale then has bracket at most $C d r^2 N$. Choose $\varepsilon_0$ and then $r_*$ small enough that the deterministic bound is below $d/2$. Thus the probability of reaching $d$ before $\sigma$ is at most $C\exp(-c/(r^2 N))$. These estimates can first be made strictly before the strong lifetimes with bounded localizers and then passed to the increasing limit. The same bound applies to $\PP(\kappa\le S)$ by \eqref{eq:flow}.

On survival of both paths through $r^2 S$ and in the absence of these two failures, the observation after Lemma~\ref{lem:tor} fits $V$ to accuracy $b/2$ on $I$. For $U$ the extra cost is $\rho^{1/4}\|h\|_4\le C\|h\|_{H^1}$, uniformly in the period by interpolation. Since $\int_I\|h\|_{H^1}^2\dd s\le c_1^{-1}e^{C_2}d$, choosing $d$ sufficiently small in terms of $l,b$ and the displayed constants guarantees a time in the interior of $I$ at which the cost is less than $b/2$. If the fitting center in scaled coordinates is $z'$, the center in physical coordinates is $x+r z'$, so this is precisely entry of $w(r^2s)$ into $\U_{\rho r}(b)$. Finally $r^2 N=r^2+r\|w_0\|_2^2$, proving \eqref{eq:step}.
\end{proof}

\begin{proof}[Proof of the quantitative assertion of Theorem~\ref{th:main}]
Take $B=R+2$ and $D=(1-\rho^2)^{-1}$. For $K,E>0$ let $p_{K,E}(r)$ be the supremum over $w_0\in\U_r(b)$ and $\|z_0\|_{H^2}<B$ of the probability of the event
\[
 \tau\wedge\beta>Dr^2,\qquad
 \sup_{t\le Dr^2}\|w(t)\|_4\le K,\qquad
 \sup_{t\le Dr^2}\|w(t)\|_2^2\le E .
\]
We claim
\begin{equation}\label{eq:rec}
 p_{K,E}(r)\le C\exp\left(-\frac{c}{r^2+rE}\right)+p_{K,E}(\rho r).
\end{equation}
Fix admissible initial states satisfying both initial caps and take the deterministic $I$ of Proposition~\ref{prop:step}. Test entry into $\U_{\rho r}(b)$ on a finite deterministic grid of times $r^2s$ in $I$. On the event of a first grid hit while both paths are alive below the caps, the conditional probability of meeting the remaining requirements is bounded by $p_{K,E}(\rho r)$ since $s+D\rho^2\le D$. More precisely, sum the bounds over the disjoint first-hit events, imposing the caps only up to the grid time for this conditioning. This uses the joint solution map and independent increments at each grid time. Increase nested grids to a dense set. Continuity and openness detect any visit on survival. For the no-visit event use \eqref{eq:step} with $\|w_0\|_2^2\le E$. This proves \eqref{eq:rec} without choosing any random fitted center.

For fixed $K$ the probability is zero at sufficiently small scales by \eqref{eq:size}. At scale $\rho^j r$ the denominator in the exponent is at most $\rho^j(r^2+rE)$. Since $\rho^{-j}\ge 1+j$ for $j\ge0$, for $r^2+rE\le1$ the sum is at most $C'\exp(-c'/(r^2+rE))$. Now take $E=2\|w_0\|_2^2$ for the specified initial state. This cap is automatic before the stops by \eqref{eq:diffen} when $r$ is small, and $r^2+rE\le C\sqrt r$. Let $K$ increase to infinity. On survival past $Dr^2$ both paths are bounded in $L^4$ there provided $\beta>Dr^2$. The remaining probability is controlled by \eqref{eq:background}. This proves \eqref{eq:main} for all $w_0\in\U_r(b)$. Choose $a$ within $b/4$ of a member of $\K$ by the solenoidal approximation above and take $\delta=b/2$. For small $r$, $\mathcal R_{r,x}a_{r,x}=E_L a$, so the stated initial neighborhood is contained in $\U_r(b)$.
\end{proof}

\section{Rough transport and the Serrin integral}\label{sec:step}

Throughout this section we assume \eqref{eq:class}. The comparison for smooth coefficients in Section~\ref{sec:noise} used $\sum_j\|\nabla b_j\|_\infty^2\le Cr^2$. The Kraichnan example has an infinite derivative sum at every $r$. The next lemma gives the extra estimate on the velocity needed to absorb the part of the noise left out of the flow.

\subsection{A bound for the gradient at successive visits}
With $b,\rho,l,M,L_0$ as in Lemma~\ref{lem:tor}, set
\begin{equation}\label{eq:G}
 \G_r=\{u\in\U_r(b):\sqrt r\,\|\nabla u\|_2\le K\}.
\end{equation}
Here $K$ will be fixed independently of the noise. For $u_0\in\U_r(b)$ write $f(y)=r u_0(ry)$ on $\T_L^3$, $L=2\pi/r$, and let $v$ denote its deterministic solution. Translation invariance allows us to apply Lemma~\ref{lem:tor} at a fitting center while retaining the original coordinates for $v$. Set
\[
 B=\|\nabla f\|_2=\sqrt r\,\|\nabla u_0\|_2,\qquad
 N=1+\|f\|_2^2\le C r^{-3/2}.
\]
The estimate on $N$ follows from \eqref{eq:size} and H\"older's inequality. Constants in this section are uniform as $r\downarrow0$. In particular, $N$ can grow with $L$ even when $B$ is bounded. An estimate for the nonlinear part alone avoids paying this factor in the gradient integral.

For a random $\mathcal F_0$-measurable $u_0$ we can and do take $I$ measurably. Shorten the common length $l$ by a factor of two once and use the first qualifying interval in a finite list with grid spacing at most the new $l$. Every original interval contains one of these. Existence through its endpoint and the bounds of the lemma are Borel by local $L^4$ continuous dependence, compactness and continuity in time. This choice needs no measurable selection of spatial centers.

\begin{lemma}[Gradient at most times]\label{lem:grad}
For $S=\max I$ we have
\begin{equation}\label{eq:g}
 \sup_{s\le S}\|v(s)\|_2^2\le N,\qquad
 \int_0^S\|\nabla v\|_2^2\dd s\le C(B^2+M^4).
\end{equation}
There is a constant $H$ independent of $B$ such that
$\|\nabla v(s)\|_2\le B+H$ off a subset of $I$ of length at most $l/16$.
\end{lemma}
\begin{proof}
The first estimate follows from deterministic energy. For fixed $L$ a mild solution from $H^1$ with bounded $L^4$ norm is strong on this interval. This follows by testing with $-\Delta v$ and bounding the nonlinear term by $\|v\|_4\|\nabla v\|_4\|\Delta v\|_2$, then interpolating and applying Gronwall. Write $v=e^{s\Delta}f+w$. Testing
\[
 \partial_s w-\Delta w=-\Pj\divg(v\otimes v),\qquad w(0)=0
\]
against $w$ yields $\int_0^S\|\nabla w\|_2^2\dd s\le\int_0^S\|v\|_4^4\dd s\le M^4$. Since $\|\nabla e^{s\Delta}f\|_2\le B$, we can take $H=4M^2/\sqrt l$.
\end{proof}

Use the same $a$ as in the proof of Theorem~\ref{th:main}, chosen within $b/4$ of a member of $\K$. Fix $K$ so large that
\begin{equation}\label{eq:margin}
 K>\|\nabla a\|_2,\qquad \sqrt\rho\,(K+H)\le 2K/3 .
\end{equation}
This is possible since $\sqrt\rho<1/2$. For all small $r$ we then have $a_{r,x}\in\G_r$. In the next coordinates the gradient norm is exactly $\sqrt\rho\,\|\nabla v\|_2$. The slack in \eqref{eq:margin} will absorb stochastic errors. The direct energy bound $\int_0^S\|\nabla v\|_2^2\dd s\le N/2$ would allow growth of order $r^{-3/2}$.

\subsection{Comparison on one scale}\label{sec:one}
Let $\vartheta$ be the end of a regular segment with horizon at least $r^2$ and initial value in $\G_r$ almost surely. Set
\[
 U(s,y)=r u(r^2s,ry),\qquad b_j(y)=\xi_j(ry),\qquad
 \beta_s^j=r^{-1}W_{r^2s}^j .
\]
By \eqref{eq:weak}, or the change of variables in \eqref{eq:scaled} with $Z=0$, $U$ solves \eqref{eq:spde} up to $\vartheta/r^2$ on $\T_L^3$ with coefficients $b_j$, drivers $\beta^j$ and initial condition $f$. In rescaled coordinates $A_j$ has coefficient $b_j$. We write $I_-,I_+$ for the two consecutive halves of $I$. Set $\theta=\alpha/32$.

\begin{proposition}[Visits to the next scale]\label{prop:stepR}
Assume \textup{(H)}. For all sufficiently small $r$, except on an event of probability at most $C\exp(-c r^{-\theta})$, either $\vartheta<r^2 S$ or
\begin{equation}\label{eq:many}
 \left|\{s\in I_\pm:u(r^2s)\in\G_{\rho r}\}\right|\ge l/4
 \quad\text{for each half}.
\end{equation}
Vertical bars on time sets denote Lebesgue measure.
\end{proposition}

\begin{proof}
\textit{Mollification and the flow.}
Use a compactly supported smooth even nonnegative mollifier of mass one, periodized on the physical torus. Write $\xi_j^\delta$ for the convolution at length $\delta$ and $\widetilde b_j(y)=\xi_j^\delta(ry)$. Take
\[
 \delta=r^{1/64},\qquad \eta=r^{7/8},\qquad
 \epsilon=C_{\sig}\delta^\alpha,\qquad \lambda=C_{\sig} r/\delta .
\]
Writing $\mathbf b=(b_j)_j$ and $\widetilde{\mathbf b}=(\widetilde b_j)_j$, we have for large enough $C_{\sig}$
\[
 \|\mathbf b-\widetilde{\mathbf b}\|_{L^\infty\ell^2}\le\epsilon,\qquad
 \|D\widetilde{\mathbf b}\|_{L^\infty\ell^2}\le\lambda .
\]
The first estimate follows by averaging spatial increments in $\ell^2$. The second follows by differentiating the kernel and scaling space. We use only $\widetilde{\mathbf b}$ in the flow
\[
 \mathrm dX_s=-\sum_j\widetilde b_j(X_s)\circ\mathrm d\beta_s^j,\qquad X_0=\id .
\]
We construct it up to a stopping time $\kappa$ such that
\begin{equation}\label{eq:flowR}
 e_s:=\|DX_s-\id\|_\infty+\|D^2 X_s\|_\infty\le\eta
 \quad(s\le1\wedge\kappa),\qquad
 \PP\{\kappa\le1\}\le C\exp(-c r^{-1/8}).
\end{equation}

Here are details controlling the growing spatial derivatives. In the original coordinates write $\Phi_t=\id+\Psi_t$ for the lifted flow of $-\sig^\delta$ and $X_s(y)=r^{-1}\Phi_{r^2s}(ry)$. Stop the periodic displacement at $H^4$ norm $a_*=c_*\eta$ and use this time divided by $r^2$ for $\kappa$. The embedding $H^4\hookrightarrow C^2$ and the factor $r$ on second derivatives of $X$ give the first claim for small fixed $c_*$. On the unit ball in $H^4$ the It\^o coefficients for $\Psi$ satisfy
\[
 \|(\xi_j^\delta\circ\Phi)_j\|_{\ell^2 H^4}\le C\delta^{-4},\qquad
 \left\|\tfrac12\textstyle\sum_j(D\xi_j^\delta\,\xi_j^\delta)\circ\Phi\right\|_{H^4}
 \le C\delta^{-5}.
\]
Indeed $\|D^k\sig^\delta\|_{L^\infty\ell^2}\le C_k\delta^{-k}$. In a derivative of a composition of order at most four, at most one derivative of $\Phi$ has order greater than two. Estimate that factor in $L^2$, and all remaining factors in $L^\infty$, using Cauchy--Schwarz for the sum. The same estimates with one more coefficient derivative give local Lipschitz continuity for fixed $\delta$. For example, along a segment between two displacements, the derivative of the composition in direction $h$ is $((D\sig^\delta)\circ\Phi)h$. The $H^4$ product estimate bounds it by a constant depending on $\delta$ times $\|h\|_{H^4}$. Thus the local Hilbert space equation supplies the flow. Pointwise evaluation and differentiation give the usual Stratonovich flow identities \cite[Chapter 4]{Kun}. The determinant stays one by incompressibility. Degree one then gives diffeomorphisms. These operations can also be obtained by truncating the noise since the mollified tails tend to zero in each $C^k_x(\ell^2)$.

The square of the stopped $H^4$ norm has upper drift $C\delta^{-8}$ and martingale bracket rate at most $Ca_*^2\delta^{-8}$. Since $a_*^2\delta^8/r^2=c_*^2r^{-1/8}$, the drift integrated to $r^2$ is below $a_*^2/2$ for small $r$. The exponential inequality for continuous martingales gives \eqref{eq:flowR}.

\paragraph{Transporting the deterministic solution.}
Put $V=(X_s)_*v(s)$ for $s\le S\wedge\kappa$, and set
\[
 C_j f=(\widetilde b_j\cdot\nabla)f-(D\widetilde b_j) f,\qquad R_j=A_j-C_j .
\]
The push-forward is solenoidal by change of variables in its pairing with a gradient. Its mean is zero since the integral of $(DX_s-\id)v$ vanishes by periodicity and incompressibility. The bracket $C_j f$ is solenoidal for solenoidal $f$. Thus on the solenoidal subspace
\begin{align*}
 R_j f&=\Pj[((b_j-\widetilde b_j)\cdot\nabla)f+(D\widetilde b_j)f],\\
 R_j^* f&=\Pj[-((b_j-\widetilde b_j)\cdot\nabla)f+(D\widetilde b_j)^\top f].
\end{align*}
Here we use the full solenoidal space including constants for adjoints. In particular,
\begin{align}
 \|Rf\|_{\ell^2L^2}+\|R^*f\|_{\ell^2L^2}
 &\le 2\epsilon\|\nabla f\|_2+2\lambda\|f\|_2,\label{eq:RR}\\
 \|Cf\|_{\ell^2L^2}&\le C\|\nabla f\|_2+\lambda\|f\|_2 .\nonumber
\end{align}
No spatial derivative of $b_j$ occurs here. In the variational sense,
\begin{equation}\label{eq:VR}
 \mathrm dV=\left(F(V)+E_s+\tfrac12\sum_j C_j^2V\right)\dd s
                  +\sum_j C_j V\dd\beta^j,\qquad
 E_s=(X_s)_*F(v)-F(V).
\end{equation}
Indeed for a smooth test field $\phi$ differentiate $\int v(s,y)\cdot DX_s(y)^\top\phi(X_s(y))\dd y$. In the $j$th Stratonovich coefficient the test field is replaced by $-(\widetilde b_j\cdot\nabla)\phi-(D\widetilde b_j)^\top\phi$. Applying this rule a second time gives the stated correction. For fixed $\delta$ all flow calculations involve smooth coefficients. The correction converges in $H^{-1}$ by the $H^1\to\ell^2 L^2$ bounds on $C$ and its adjoints. The deterministic time derivative pairs with the transformed test field by the strong regularity in the proof of Lemma~\ref{lem:grad}.

\paragraph{Relative energy at the available regularity.}
The deterministic error and convection estimates \eqref{eq:drift} and \eqref{eq:re} apply unchanged. They use only volume preservation, the bound on $e_s$, and $\|v(s)\|_4\le M$. Put $h=U-V$. We record a sharper consequence of the formula for $\nabla V$,
\begin{equation}\label{eq:sharp}
 \|\nabla V\|_2\le(1+C\eta)\|\nabla v\|_2+C\eta\sqrt N,\qquad
 \int_0^{S\wedge\kappa}\|\nabla V\|_2^2\dd s\le C_K.
\end{equation}
Indeed $\eta^2 N\le C r^{1/4}$ and $B\le K$ in \eqref{eq:g}.

For the energy formula we work up to $\chi=S\wedge\kappa\wedge(\vartheta/r^2)$. The finite Serrin integral gives $F(U)\in L^2_s H^{-1}$ there because $\|U\otimes U\|_2=\|U\|_4^2$. All diffusions belong to $L^2_s\ell^2 L^2$ and their corrections to $L^2_s H^{-1}$. This justifies the variational It\^o formula for $\|h\|_2^2$. More explicitly, apply the finite-dimensional formula to Fourier projections of the stopped equation. The drift pairings converge in $L^1_s$ by $L^2_s H^1$ convergence before the stop. The stochastic integrals converge uniformly in probability by localization, the pathwise $L^2$ bound from weak continuity and dominated convergence in the bracket. A subsequence gives a continuous version of the squared norm, equal at every time to the norm of the weakly continuous process by convergence of the projections. This also yields strong $L^2$ continuity.

The contribution of channel $j$ to the drift in $\mathrm d\|h\|_2^2$ is exactly
\begin{align}
 &\la h,A_j^2 U-C_j^2 V\ra+\|A_j h+R_j V\|_2^2 \nonumber\\
 &\hspace{9mm}=\la A_jh,R_jV\ra+\la R_j^*h,C_j V\ra+\|R_j V\|_2^2 .
 \label{eq:cancel}
\end{align}
To verify this at the stated regularity, apply $A_j$ and $C_j$ from $L^2$ into $H^{-1}$ by duality. As forms on solenoidal $H^1$ fields we have
\[
 \la h,(A_j^2-C_j^2)V\ra
 =\la h,(A_j R_j+R_j C_j)V\ra
 =-\la A_j h,R_j V\ra+\la R_j^* h,C_j V\ra .
\]
The term $\la h,A_j^2 h\ra$ cancels $\|A_jh\|_2^2$ and one copy of the mixed term survives. Only $A_j$ is used as a skew operator. In particular, $R_jV$ only needs to belong to $L^2$. All sums converge by Cauchy--Schwarz. In particular the second term on the right, summed in $j$, costs at most
\[
 (\epsilon\|\nabla h\|_2+\lambda\|h\|_2)
 (C\|\nabla V\|_2+\lambda\|V\|_2).
\]
Use Young's inequality here and for the first term of \eqref{eq:cancel}. Equations \eqref{eq:drift} and \eqref{eq:re}, with $\epsilon,\lambda\le1$, give constants $c_1,C_2,C_3>0$ such that
\begin{align}
 \mathrm d\|h\|_2^2+c_1\|h\|_{H^1}^2\dd s
     &\le C_2\|h\|_2^2\dd s+g_s\dd s+\mathrm dM_s,\label{eq:energyR}\\
 g_s&=C_3\big[(\epsilon^2+\lambda^2)\|\nabla V\|_2^2+\lambda^2\|V\|_2^2
             +\eta^2(\|v\|_{H^1}^2+\|v\|_4^4)\big],\nonumber\\
 \mathrm dM_s&=2\sum_j\la h,R_jV\ra\dd\beta_s^j,\qquad
 \mathrm d[M]_s\le C\|h\|_2^2 g_s\dd s.\nonumber
\end{align}
The martingale uses $\la h,A_jh\ra=0$. By \eqref{eq:g} and \eqref{eq:sharp},
\begin{equation}\label{eq:small}
 \int_0^\chi g_s\dd s
 \le C_K\big[\epsilon^2+(\lambda^2+\eta^2)N\big]
 \le C_K(r^{\alpha/32}+r^{15/32}+r^{1/4})\le C'_K r^\theta .
\end{equation}
Here $\lambda^2N\le C r^{2-2/64-3/2}$ and $\eta^2N\le C r^{7/4-3/2}$. The rough error $\epsilon^2$ multiplies the bounded gradient integral in \eqref{eq:sharp}. Replacing this integral by $CN$ would lose the decay for every $0<\alpha<1$.

\paragraph{Many good times.}
Multiply \eqref{eq:energyR} by $e^{-C_2s}$. Since $h(0)=0$, up to $\chi$ we have
\[
 Z_s=e^{-C_2s}\|h(s)\|_2^2+
 c_1\int_0^s e^{-C_2q}\|h(q)\|_{H^1}^2\dd q
 \le C'_K r^\theta+\int_0^s e^{-C_2q}\dd M_q .
\]
Stop also when $Z$ reaches a fixed $d>0$. The weighted martingale then has bracket bounded by $C d r^\theta$. For small $r$ the deterministic term is below $d/2$. The probability of reaching $d$ by $\chi$ is at most $\exp(-c_d r^{-\theta})$. The flow failure in \eqref{eq:flowR} satisfies the same bound after adjusting constants.

Suppose neither failure occurs and $\vartheta\ge r^2S$. Then $\int_I\|h\|_{H^1}^2\dd s\le C d$. The geometric observation \eqref{eq:smallX} gives the next fit for $V$ with error below $b/2$. The additional error for $U$ is at most $\rho^{1/4}\|h\|_4\le C\|h\|_{H^1}$. Outside the exceptional times of Lemma~\ref{lem:grad} we also have
\[
 \sqrt{\rho r}\,\|\nabla u(r^2s)\|_2
 \le\sqrt\rho\,\big[(1+C\eta)(K+H)+C\eta\sqrt N+\|h(s)\|_{H^1}\big].
\]
Since $\eta\sqrt N=O(r^{1/8})$, \eqref{eq:margin} gives both conditions for $\G_{\rho r}$ whenever $\|h\|_{H^1}$ is below a small fixed threshold and $r$ is small. Choose $d$ so that times above this threshold occupy at most $l/16$. Removing both exceptional sets leaves at least $l/4$ in each half. This proves \eqref{eq:many}.
\end{proof}

\subsection{Iteration using the Serrin integral}\label{sec:iter}

Take $D=(1-\rho^2)^{-1}$ as before, and recall $\mathcal J_t$ from \eqref{eq:segment}. For $J\ge0$ let $p_J(r)$ be the supremum of
\[
 \PP\{\vartheta=Dr^2,\ \mathcal J_\vartheta(u)\le J\}
\]
over all regular segments of horizon $Dr^2$ with $\mathcal F_0$-measurable initial value in $\G_r$ almost surely. Set $p_J=0$ for $J<0$. We claim
\begin{equation}\label{eq:recR}
 p_J(r)\le C e^{-c r^{-\theta}}+\frac4l\,p_{J-a_0}(\rho r),
 \qquad a_0=\frac{l c_0^8}{4\rho^2}>0.
\end{equation}

Fix one segment in the supremum, let $A=\{\vartheta=Dr^2,\ \mathcal J_\vartheta(u)\le J\}$ and denote the exceptional event of Proposition~\ref{prop:stepR} by $F_{\rm bad}$. On $A\setminus F_{\rm bad}$ the visits in the first half of $I$ contribute at least
\[
 r^2(l/4)\big(c_0(\rho r)^{-1/4}\big)^8=a_0
\]
to $\mathcal J$ by \eqref{eq:size}. For $t=r^2s$, $0\le s\le1$, put
\[
 E_t=\{\vartheta>t,\ u(t)\in\G_{\rho r},\ \mathcal J_t(u)\ge a_0\}.
\]
By the visits in the second half, we have the pathwise bound
\[
 (l/4)\one_{A\setminus F_{\rm bad}}
 \le\int_0^1\one_{A\cap E_{r^2s}}\dd s .
\]
The right side imposes no condition on the comparison with the deterministic solution. This matters because that comparison may involve future increments.

For fixed $s$ only $E_t\in\mathcal F_t$ is used for conditioning. When it has positive probability, restrict the probability law to $E_t$ and normalize. By independent increments the future drivers, shifted to start at zero, are Brownian relative to the shifted filtration under this law. The shifted process, stopped after $(\vartheta-t)\wedge D(\rho r)^2$ and kept constant thereafter, is an admissible segment at scale $\rho r$. Indeed the tested equations subtract at time $t$, and stochastic integrals on the new interval agree with the shifted ones by approximation by simple integrands and localization. On $A\cap E_t$ this segment reaches its horizon since $s+D\rho^2\le D$, and the remaining integral is at most $J-a_0$. If $J<a_0$ then $A\cap E_t$ is empty. In all cases
\[
 \PP(A\cap E_t)\le\PP(E_t)p_{J-a_0}(\rho r).
\]
Taking expectations in the pathwise bound and using Fubini proves \eqref{eq:recR}. We need neither a Markov selection nor continuity of the paths in $H^1$.

For each finite $J$ the recursion terminates after at most $\lfloor J/a_0\rfloor+1$ steps. Its right side is bounded by
\[
 C\sum_{i\ge0}(4/l)^i \exp(-c r^{-\theta}\rho^{-i\theta})
 \le C' \exp(-c r^{-\theta})
\]
for all small $r$, since $\rho^{-i\theta}\ge1+i(\rho^{-\theta}-1)$. Now let $J$ tend to infinity for each segment. We have proved \eqref{eq:quant} for all initial laws supported on $\G_r$. This proves part 2 of Theorem~\ref{th:rough}.

\subsection{A comparison independent of the return hypothesis}\label{sec:uncond}

This subsection uses the comparison up to a fixed regular time only. For any compactly supported smooth solenoidal $a$ on $\R^3$, let $v$ be its deterministic whole-space mild solution with maximal $L^4$ lifetime $T_a$. Define
\[
 J_a(S)=
 \begin{cases}
 \displaystyle\int_0^S\|v(s)\|_{L^4(\R^3)}^8\dd s,& S<T_a,\\
 +\infty,& S\ge T_a .
 \end{cases}
\]
The second line agrees with the limit from below when $T_a<\infty$. Indeed the contraction estimate \eqref{eq:heat}, or its whole-space version by dilation, gives a lifespan of at least $c\|v(s)\|_4^{-8}$ from time $s$ for nonzero data. Thus $\|v(s)\|_4^8\ge c/(T_a-s)$ when $T_a$ is finite.

\begin{proposition}[One-sided comparison]\label{prop:uncond}
Fix $a$, a noise satisfying \eqref{eq:class}, $0<S<\infty$ and $0\le A<J_a(S)$. For all sufficiently small $r$, every regular segment with initial value $a_{r,x}$ and horizon $T=r^2S$ satisfies
\begin{equation}\label{eq:one}
 \PP\{\vartheta=T,\ \mathcal J_\vartheta(u)\le A\}\le C\exp(-c r^{-\alpha/32}).
\end{equation}
The constants may depend on $a,\sig,S,A$, uniformly in $x$. For a global weak solution as in Section~\ref{sec:results}, the same upper bound applies to $\PP\{\mathcal J_T(u)\le A\}$.
\end{proposition}

\begin{proof}
Choose $0<S'<\min(S,T_a)$ with $J_a(S')>A$. Use coordinates centered at $x$. At the new period $L=2\pi/r$, the initial data are $E_La$ and the noise is $\sig(x+r\,\cdot)$. Let $v_L$ be the deterministic periodic solution. The heat kernel consistency and mild stability in the first two paragraphs of the proof of Lemma~\ref{lem:tor} yield
\[
 \sup_{s\le S'}\|v_L(s)-E_L v(s)\|_4\to0,\qquad
 \int_0^{S'}\|v_L(s)\|_4^8\dd s\longrightarrow J_a(S').
\]
Apply that argument on finitely many subintervals of length at most one if necessary. Here the initial data agree exactly, and the whole-space image of $[0,S']$ is compact in $L^4$. This step uses no returning profile.

Use the flow and relative energy estimates of Section~\ref{sec:one} through $S'$ in the rescaled variables. Their inputs are just a uniform $L^4$ bound for $v_L$, a bound for its initial $L^2$ norm and an integrated gradient bound. The latter two follow from the fixed norm $\|a\|_2$ by energy. The flow estimate uses physical time $r^2S'$ in place of $r^2$, changing only constants. It follows from \eqref{eq:energyR}--\eqref{eq:small} and the stopped martingale estimate that for each fixed $d>0$, outside a set of probability at most $C_d\exp(-c_d r^{-\alpha/32})$, on $\{\vartheta=T\}$ we have
\[
 \int_0^{S'}\|U-V\|_4^2\dd s\le C_{S'}d,\qquad
 (1-\eta)\|v_L(s)\|_4\le\|V(s)\|_4\le (1+\eta)\|v_L(s)\|_4.
\]
The second inequality uses volume preservation and the derivative bound. Convexity gives $\|U\|_4^8\ge\|V\|_4^8-8\|V\|_4^7\|U-V\|_4$. By scaling and Cauchy--Schwarz,
\[
 \mathcal J_T(u)\ge\int_0^{S'}\|U(s)\|_4^8\dd s
 \ge (1-\eta)^8\int_0^{S'}\|v_L(s)\|_4^8\dd s-C\sqrt d>A
\]
for $d$ small and then $r$ small. This proves \eqref{eq:one}. For the weak solution stop at the first exceedance of $A+1$ as in Section~\ref{sec:results}.
\end{proof}

For example, suppose a fixed noise and some sequence $r\downarrow0$ give probability bounded away from zero of a full segment with $\mathcal J_T(u)\le A$ for some finite $A$. Then $T_a>S$ and $J_a(S)\le A$. This implication holds without any deterministic blowup hypothesis. Divergence of an integral along a sequence of concentrations would still allow a finite integral at every fixed scale. The infinite sequence of returns in Section~\ref{sec:iter} serves a different purpose, namely to obtain failure of regularity at a fixed initial scale.

\section{Reaching a small scale with positive probability}\label{sec:support}

The quantitative estimates allow the required scale to depend on the noise. To choose the initial datum first, we follow a finite part of a deterministic trajectory. A positive probability of access suffices, and an earlier loss of regularity already gives the desired conclusion. The argument below also allows the finite-dimensional controls needed in Section~\ref{sec:as}.

\begin{lemma}[Access or an earlier stop]\label{lem:access}
Assume either \eqref{eq:class} or \eqref{eq:smooth}. Let $v$ be a deterministic strong solution in $C([0,S];\Hone)\cap L^2(0,S;\Hs)$ of
\[
 \partial_t v=F(v)+f
\]
where $f$ is a bounded measurable control in a fixed finite span of additive fields, zero if these are absent. Suppose $v(J)$ lies in an $H^1$-open set $\mathcal V\subset\Hone$ for a closed interval $J\subset(0,S]$ of positive length. There are an $L^2$ neighborhood $\mathcal N$ of $v(0)$ and a number $p_0>0$ such that every regular segment of horizon at least $S$ with deterministic initial value $u_0\in\mathcal N\cap\Hone$ satisfies
\begin{equation}\label{eq:access}
 \frac1{|J|}\int_J\PP\{\vartheta\le t\ \text{or}\ (\vartheta>t,\ u(t)\in\mathcal V)\}\dd t\ge p_0.
\end{equation}
For the maximal solution under \eqref{eq:smooth}, the same conclusion holds with $\tau$ in place of $\vartheta$.
\end{lemma}

\begin{proof}
First take $v$ and $f$ smooth. List all channels as $H_i(u)=A_i u+g_i$ with independent drivers $W^i$. On each channel either $\xi_i=0$ or $g_i=0$, so the correction is still $\tfrac12\sum_i A_i^2u$. Write $f=\sum_i\theta_i g_i$ with $\theta_i=0$ outside finitely many additive indices, choosing the coefficients by a fixed linear right inverse on the span. In the smooth case fix any $0<\alpha<1$. In both cases $\sig\in C^\alpha_x(\ell^2)$. Let
\[
 b_m^2=\sup_x\sum_{i>m}|\xi_i(x)|^2+\sum_{i>m}\|g_i\|_2^2.
\]
Then $b_m\to0$ by compactness of the image of $\sig$ in $\ell^2$ and summability of the additive trace. We can pad a finite list with zero channels on an independent product space. Constants below may depend on the fixed noises.

\paragraph{Changing finitely many drivers.}
Take $m$ containing all controlled indices. Write $W_{[m]}$ for the vector of the first $m$ drivers and $Y(t)=W_{[m]}(t)-\int_0^t\theta(s)\dd s$. For $n>1$ let $\zeta_1=\inf\{t:|Y(t)|\ge1\}$ and set
\[
 \gamma_t=(\theta(t)-nY(t))\one_{\{t<\zeta_1\}},\qquad
 L_n=\exp\left(\int_0^S\gamma_t\cdot\mathrm dW_{[m]}(t)
                    -\tfrac12\int_0^S|\gamma_t|^2\dd t\right).
\]
Boundedness of $\gamma$ gives $\E L_n=1$ and $\E L_n^2\le\exp(S(n+\|\theta\|_\infty)^2)$ by using the exponential for $2\gamma$. Under $\Q_n=L_n\PP$ the shifted drivers $\widetilde W^i=W^i-\int_0^\cdot\gamma_i\dd t$ for $i\le m$ together with the unchanged tail are Brownian motions on $[0,S]$. Until $\zeta_1$ the process $Y$ satisfies $\mathrm dY=\mathrm d\widetilde W_{[m]}-nY\dd t$.

In this section use the new physical mollification length and stopping time
\begin{equation}\label{eq:delta}
 \delta=n^{-1/2},\qquad d_\delta=\delta^{1-\alpha/4},\qquad
 \zeta=\inf\{t:|Y(t)|\ge d_\delta\}.
\end{equation}
By comparison up to $\zeta$ with the unstopped Ornstein--Uhlenbeck process,
\begin{equation}\label{eq:OU}
 \Q_n(\zeta\le S)\le C_m(1+nS)\exp(-c_m n^{\alpha/4})\longrightarrow0.
\end{equation}
Indeed subdivide at spacing $1/n$. At each left endpoint the variance of each coordinate is at most $1/(2n)$. On each interval use the integrating factor $e^{n(t-t_0)}$ for the stochastic convolution from its left endpoint $t_0$. The resulting martingale has bracket at most $C/n$ per coordinate. Apply the Gaussian and martingale tail bounds at a fixed multiple of $d_\delta/\sqrt m$ and sum.

\paragraph{A comparison field with two correction terms.}
Write $\widetilde A_i=\Pj((\xi_i^\delta\cdot\nabla)\,\cdot\,)$ and define
\[
 h_i=\widetilde A_i v+g_i,\qquad k_{ij}=\widetilde A_i h_j,\qquad
 V=v+\sum_{i\le m} Y_i h_i+\tfrac12\sum_{i,j\le m}Y_iY_j k_{ij}.
\]
These fields are solenoidal and mean zero. For $i,j\le m$, uniformly in $t\le S$,
\begin{align}
 \|h_i\|_2&\le C_v,\quad
 \|h_i\|_{H^a}\le C_v\delta^{\alpha-a}\quad(a=1,2),\nonumber\\
 \|k_{ij}\|_2&\le C_v\delta^{\alpha-1},\qquad
 \|k_{ij}\|_{H^1}\le C_v\delta^{\alpha-2} .\label{eq:moll}
\end{align}
The same bounds hold for their time derivatives. They follow from $\|D^a\xi_i^\delta\|_\infty\le C\delta^{\alpha-a}$ for $a\ge1$, boundedness of the projection on Sobolev spaces and smoothness of $v$. In the $H^1$ norm of $k_{ij}$ the product of two first derivatives costs at most $C_v\delta^{2\alpha-2}$. Constants may depend on the full fixed coefficient norm. For $t\le\zeta\wedge S$ this gives
\begin{equation}\label{eq:Vclose}
 \|V-v\|_{H^1}\le C_{v,m}(d_\delta\delta^{\alpha-1}
                   +d_\delta^2\delta^{\alpha-2})\le C_{v,m}\delta^{\alpha/2}.
\end{equation}
Time derivatives of $h_i,k_{ij}$ with the same multipliers have the same bound.

The linear term in the fast drift will carry a factor $nY_i$. The elementary $L^2$ estimate for the mollification error would be too large. We gain an additional power of $\delta$ in the following negative-norm estimate,
\begin{equation}\label{eq:extra}
 \|(A_i-\widetilde A_i)v\|_{H^{-1}}\le C_v\delta^{1+\alpha}.
\end{equation}
Indeed, for the even mollifier $\chi_\delta$,
\[
 \int(\xi_i-\xi_i^\delta)\cdot G
 =\tfrac12\int \chi_\delta(z)\int
 [\xi_i(x)-\xi_i(x-z)]\cdot[G(x)-G(x-z)]\dd x\dd z .
\]
In the pairing with $\phi\in H^1$, take $G=(\nabla v)^\top\Pj\phi$. Its $H^1$ norm is bounded by $C_v\|\phi\|_{H^1}$. The increment of $G$ in $L^1$ is bounded by $C|z|\|G\|_{H^1}$ on this fixed torus. This proves \eqref{eq:extra}.

\paragraph{Bounds on the residuals.}
Before $\zeta$, the drift of the equation for $u$ evaluated at $V$ under $\Q_n$ is
\[
 F(V)+f+\tfrac12\sum_i A_i^2 V-n\sum_{i\le m}Y_i H_i(V) .
\]
The control contributes $f$ because the nonzero $\theta_i$ are on additive channels. The equation evaluated at $V$ has diffusion $(H_i(V))_i$. Let $D_n$ and $(d_i)$ denote these two quantities minus the corresponding coefficients of $V$. We show
\begin{equation}\label{eq:res}
 \|D_n\|_{H^{-1}}^2+\sum_i\|d_i\|_2^2
 \le C_v b_m^2+C_{v,m}\delta^{\alpha/2}
 \quad(t\le S,\ t<\zeta).
\end{equation}
Here the coefficient of $b_m^2$ is independent of $m,n$. All subsequent estimates are for fixed $m$ and $n$ sufficiently large.

It\^o's formula for $V$ gives its drift as
\begin{align*}
 &F(v)+f+\sum_{i\le m}Y_i\dot h_i
       +\tfrac12\sum_{i,j\le m}Y_iY_j\dot k_{ij}\\
 &\qquad -n\sum_{i\le m}Y_i h_i-n\sum_{i,j\le m}Y_iY_j k_{ij}
              +\tfrac12\sum_{i\le m}k_{ii}.
\end{align*}
In the difference the terms carrying $n$ are precisely
\begin{align*}
 &-n\sum_{i\le m}Y_i(A_i-\widetilde A_i)v
 -n\sum_{i,j\le m}Y_iY_j(A_i-\widetilde A_i)h_j\\
 &\hspace{24mm}-\tfrac n2\sum_{i,j,k\le m}Y_iY_jY_k A_i k_{jk}.
\end{align*}
For every $g\in L^2$ we have $\|A_i g\|_{H^{-1}}\le C\|g\|_2$ and
$\|(A_i-\widetilde A_i)g\|_{H^{-1}}\le C\delta^\alpha\|g\|_2$ by incompressibility. By \eqref{eq:extra} for the first term and \eqref{eq:moll} for the others, their combined $H^{-1}$ norm is at most
\begin{align}
 C_{v,m}n\big(d_\delta\delta^{1+\alpha}
      +d_\delta^2\delta^\alpha+d_\delta^3\delta^{\alpha-1}\big)
 &\le C_{v,m}\big(\delta^{3\alpha/4}+\delta^{\alpha/2}+\delta^{\alpha/4}\big).
 \label{eq:fast}
\end{align}
The second correction in $V$ cancels the part of the quadratic term with the mollified operators. Without it $n|Y|^2$ alone would give no small factor. The order of the two operators has been retained throughout.

For the remaining drift terms, \eqref{eq:Vclose} and \eqref{eq:weak} bound the cost of replacing $V$ by $v$ in $F$ and the full It\^o correction by $C_{v,m}\delta^{\alpha/2}$ in $H^{-1}$. Here $F$ is locally Lipschitz from $H^1$ to $H^{-1}$, and $\|V\|_{H^1}\le 1+\sup_t\|v(t)\|_{H^1}$ for large $n$. At $v$, the tail of the correction costs $C_v b_m^2$. For each retained index $A_i g_i=\widetilde A_i g_i=0$, so
\[
 A_i^2 v-k_{ii}=A_i(A_i-\widetilde A_i)v+(A_i-\widetilde A_i)h_i .
\]
The first term is bounded in $H^{-1}$ by $C\|(A_i-\widetilde A_i)v\|_2\le C_v\delta^\alpha$, and the second by $C\delta^\alpha\|h_i\|_2$.

For $i\le m$ the diffusion of $V$ is $h_i+\tfrac12\sum_{j\le m}Y_j(k_{ij}+k_{ji})$, and it vanishes for $i>m$. Replacing $H_i(V)$ by $H_i(v)$ costs $C_{v,m}\delta^{\alpha/2}$ in $\ell^2 L^2$. The remaining difference costs at most
$C_v b_m+C_{v,m}(\delta^\alpha+d_\delta\delta^{\alpha-1})$ by \eqref{eq:moll}. Squaring the bounds and using \eqref{eq:fast} proves \eqref{eq:res}.

\paragraph{Using the change of measure.}
Let $w=u-V$ and $\chi=\vartheta\wedge\zeta\wedge S$. Up to $\chi$ under $\Q_n$ we have
\begin{align*}
 \mathrm dw={}&\left[F(u)-F(V)+\tfrac12\sum_i A_i^2w
      -n\sum_{i\le m}Y_i A_iw+D_n\right]\dd t\\
 &+\sum_i(A_iw+d_i)\dd\widetilde W^i ,
\end{align*}
where $\widetilde W^i=W^i$ for $i>m$. In the relative energy, $-n\sum_{i\le m}Y_i A_i w$ pairs to zero against $w$. The correction in $w$ cancels $\sum_i\|A_i w\|_2^2$. The remaining cross term satisfies
\[
 2\sum_i|\la A_iw,d_i\ra|
 \le\tfrac14\|\nabla w\|_2^2+C\sum_i\|d_i\|_2^2.
\]
By \eqref{eq:re}, Young's inequality for $2\la w,D_n\ra$ and \eqref{eq:res}, an exponential time weight as in \eqref{eq:energyR} gives
\begin{equation}\label{eq:accessbound}
 \E_{\Q_n}\int_0^\chi\|w(t)\|_{H^1}^2\dd t
 \le C_{M_0,S}\|u_0-v(0)\|_2^2+C_{v,S} b_m^2+C_{v,m,S}\delta^{\alpha/2}.
\end{equation}
Here $M_0>1+\sup_{t\le S}\|v(t)\|_4$ bounds $\|V\|_4$ by \eqref{eq:Vclose} for $n$ large enough at each fixed $m$. The coefficient on the initial error depends only on $M_0,S$ and the fixed noise. In particular, the factor $n$ in the feedback never multiplies the energy of $w$. For expectations, first localize the martingale and then use Fatou's lemma. Equivalence of the measures preserves all pathwise finiteness conditions.

Choose $\lambda_0>0$ so that the $2\lambda_0$ neighborhood of $v(J)$ in $\Hone$ lies inside $\mathcal V$. This is possible by compactness. First choose $\|u_0-v(0)\|_2$ small, then $m$ large and finally $n$ large so that the right side of \eqref{eq:accessbound} is below $\lambda_0^2 |J|/4$, the error in \eqref{eq:Vclose} is below $\lambda_0$, and the probability in \eqref{eq:OU} is below $1/4$. At an independent uniform time in $J$, failure of the event in \eqref{eq:access} on $\{\zeta>S\}$ requires $t<\chi$ and $\|w(t)\|_{H^1}\ge\lambda_0$, up to null endpoints. Its probability under $\Q_n$ times the uniform law is at most $1/4$ by \eqref{eq:accessbound}. Hence the desired event on this product space has probability at least $1/2$. Cauchy--Schwarz gives \eqref{eq:access} under the original measure with $p_0=\tfrac14\exp(-S(n+\|\theta\|_\infty)^2)$. This number is uniform for all segments in the selected neighborhood.

\paragraph{Approximation of a strong reference trajectory.}
Approximate $v(0)$ in $H^1$ and $f$ in $L^2_t L^2_x$ by smooth data and controls in the same control space. The approximating trajectories exist through $S$ and converge to $v$ in $C_t H^1\cap L^2_t H^2$. For clarity, let $z$ be the difference and $e$ the forcing error. In the $H^1$ test, use
\[
 \|(v\cdot\nabla)z\|_2+\|(z\cdot\nabla)v\|_2
 \le C\|v\|_{H^2}\|z\|_{H^1},\qquad
 \|(z\cdot\nabla)z\|_2\le C\|z\|_{H^1}^{3/2}\|z\|_{H^2}^{1/2}.
\]
As long as $\|z\|_{H^1}\le1$ we get
\[
 \partial_t\|z\|_{H^1}^2+c\|z\|_{H^2}^2
 \le C(1+\|v\|_{H^2}^2)\|z\|_{H^1}^2+C\|e\|_2^2.
\]
Gronwall and continuation give the claim. We may choose a common upper bound $M_0$ and a common margin $\lambda_0$ for all sufficiently good approximations. The coefficient of the initial error in \eqref{eq:accessbound} is then common. Thus an admissible radius for the initial error can be chosen before fixing one smooth approximation, followed by $m$ and $n$. Its ball contains an $L^2$ neighborhood of the original initial value.

Finally, under \eqref{eq:smooth}, apply \eqref{eq:access} with end times given by the strong localizers capped at $S+1$. For each $t\in J$ the indicators converge to the analogous indicators with $\tau$, including on $\{\tau=t\}$. Dominated convergence proves the last assertion.
\end{proof}

\begin{proof}[Proof of the common open set in Theorems~\ref{th:rough} and~\ref{th:main}]
Choose $r_{\rm in}$ small enough for all the deterministic conclusions, $D r_{\rm in}^2<1$ and $a_{r_{\rm in},0}\in\U_{r_{\rm in}}(b)$. Let
\[
 \mathcal O=\U_{r_{\rm in}}(b).
\]
Fix $u_0\in\mathcal O$ and now fix the noise. Starting at $u_0$, follow the unforced deterministic motion and take the scales $r_j=\rho^j r_{\rm in}$. At each step choose an interior time satisfying Lemma~\ref{lem:tor} and the gradient bound of Lemma~\ref{lem:grad}. There is a positive measure of such times. The fit at the next visit has error below $b/4$. The rescaled gradient norms $B_j$ at the visits satisfy
\[
 B_{j+1}\le\sqrt\rho\,(B_j+H).
\]
By \eqref{eq:margin} the affine contraction has fixed point strictly below $K$. Thus after finitely many steps we reach a visit $j\ge1$ with $B_j<K$, and we can take $r'=r_j$ arbitrarily small. Each finite itinerary lies within the strong deterministic lifetime.

For \eqref{eq:class} take $r'$ so small that the bound \eqref{eq:quant} on all of $\G_{r'}$ is at most $1/2$. For \eqref{eq:smooth} use instead the corresponding bound on all of $\U_{r'}(b)$ at the end of Section~\ref{sec:noise}, with zero initial background. By strong continuity there is a closed interval $J$ of positive length around this visit, within the last return interval, where the deterministic trajectory lies in the $H^1$-open set
\[
 \mathcal V=\{u\in\U_{r'}(b):\sqrt{r'}\|\nabla u\|_2<K\}\subset\G_{r'} .
\]
Its right endpoint $S$ satisfies $S+D(r')^2\le D r_{\rm in}^2<1$ by summing the geometric series.

For a regular segment of horizon one in the rough case, at each $t\in J$ restrict the law to $E_t=\{\vartheta>t,\ u(t)\in\mathcal V\}$ and shift it as in Section~\ref{sec:iter}. The quantitative bound gives $\PP(\{\vartheta=1\}\cap E_t)\le\PP(E_t)/2$. Averaging over $J$ and using Lemma~\ref{lem:access} with $f=0$ yields
\[
 \PP\{\vartheta<1\}\ge\frac1{|J|}\int_J
   \big[\PP(\vartheta\le t)+\tfrac12\PP(E_t)\big]\dd t\ge p_0/2 .
\]
For the smooth case use the last assertion of Lemma~\ref{lem:access} and the strong restart at $t$ to obtain $\PP\{\tau\le1\}\ge p_0/2$. Both conclusions use the same initial set $\mathcal O$. The number of deterministic steps and the lower bound may depend on the noise.
\end{proof}

\section{Almost sure finite lifetime}\label{sec:as}

We first check controllability for two particular sets of directions. The argument uses the saturation criterion of Shirikyan \cite[Theorem~2.2]{Sh}. The quantitative probability estimate will follow separately from a killed energy inequality.

\begin{lemma}[Generation by six real waves]\label{lem:six}
Starting with \eqref{eq:six}, the saturation spaces of \cite{Sh} contain every solenoidal mean-zero trigonometric polynomial in their union.
\end{lemma}
\begin{proof}
For a smooth solenoidal field write $B(u)=\Pj((u\cdot\nabla)u)$. For a finite-dimensional space $E$ of smooth fields the next saturation space is the largest linear subspace of the set of elements $\eta-\sum_j c_j B(v_j)$ with $\eta,v_j\in E$ and $c_j>0$. The defining set is a convex cone, so a vector and its negative in the cone give an entire available line. We apply this operation successively starting with the real span in question. By \cite[Definition~2.1 and Theorem~2.2]{Sh}, density of the union in mean-zero solenoidal $L^2$ suffices for approximate controllability between arbitrary $\Hone$ states in any positive time, using bounded controls in the original span with terminal approximation in $H^1$. Two single waves have $B(v)=B(w)=0$. Thus the two signs of their cross term are available from $-B(v\pm w)$, so its span is included. A real polarization $a\perp k$ is called available at $k$ when both sine and cosine with that polarization are available. Complexifying the bilinear cross term and taking real and imaginary parts shows that from $(k,a)$ and $(l,b)$ one obtains at $k+l\ne0$ the polarization
\begin{equation}\label{eq:polar}
 P_{k+l}\big((a\cdot l)b+(b\cdot k)a\big),
\end{equation}
where $P_m$ projects onto $m^\perp$. Both signs of each frequency are allowed. All uses of finitely many waves occur in a common saturation space because the spaces increase.

If all polarizations at $k$ are available, $b\cdot k\ne0$ and $|k|\ne |l|$, then all polarizations at $k+l$ result. Indeed if the vector inside $P_{k+l}$ is parallel to $k+l$, its scalar products with $k$ and $l$ are equal. As $|k|\ne|l|$, the vector vanishes. Its scalar product with $k$ gives $a\cdot l=0$, hence $a=0$. This proves injectivity between two planes.

Let $s_i=\pm1$. Combining $s_1 e_1$ with $s_2 e_2$ gives the polarization $e_3$ up to a nonzero factor, and cyclically. Combining this pair frequency with $s_3 e_3$ gives the projection of $s_3e_1+s_1e_3$ at $(s_1,s_2,s_3)$. Its cyclic variants span the whole plane after projection, since reflection of the signs reduces them up to signs to the three vectors $e_1+e_3,e_2+e_1,e_3+e_2$ projected off $(1,1,1)$. Now subtract any one signed axis from the triple using its original cyclic polarization. The injectivity test gives all polarizations at every signed pair. To get a full axis $s_i e_i$, use a pair containing that axis and its cyclic predecessor, then subtract the predecessor using polarization $e_i$.

Finally every nonaxial integer frequency with $\ell^1$ length at least three can be obtained by adding a signed axis to a nonaxial frequency of length one less. Indeed subtract a signed axis from a coordinate of largest absolute value. This leaves at least two nonzero coordinates, whether the maximum is one or larger. The two summands are nonparallel and have different Euclidean lengths. The already full axis supplies $b\cdot k\ne0$. This proves the nonaxial assertion by induction. For $|n|\ge2$ obtain $ne_i$ as $(ne_i+e_j)-e_j$, $j\ne i$, by the same test.
\end{proof}

\begin{lemma}[A generic triple of single-frequency fields]\label{lem:three}
Let $a_i,b_i$ be real first harmonics on the circle, for $i=1,2,3$. For each $i$ suppose the two coefficient vectors in the basis $(\sin,\cos)$ are linearly independent and have nonzero inner product. Then the three fields
\begin{equation}\label{eq:generic}
 e_{i+1}a_i(x_i)+e_{i+2}b_i(x_i),\qquad i=1,2,3,
\end{equation}
generate every mean-zero solenoidal trigonometric polynomial by saturation. Consequently the unforced drift with controls in their span is approximately controllable in $H^1_\sigma$ in any prescribed positive time. No pair of single-frequency fields has this controllability property.
\end{lemma}
\begin{proof}
Call a field available if it belongs to the increasing union of the saturation spaces. If $v,w$ are available and $B(v)=B(w)=0$, their projected cross term is available by the sign argument in Lemma~\ref{lem:six}.

Take a cyclic pair $i,i+1$. Translate the coordinates $x_i,x_{i+1}$ to variables $x,y$ and normalize the two fields by constants. In the frame $e_i,e_{i+1},e_{i+2}$ they then have the form
\[
 (0,\sin x,p\sin x+q\cos x),\qquad
 (\sin y,0,r\sin y+s\cos y).
\]
Here $p,r$ are nonzero by the inner product condition and $q,s$ are nonzero by linear independence. Each translation acts by an orthogonal transformation on the corresponding pair of coefficient vectors. The planar part of their cross term is $-\nabla(\cos x\cos y)$, removed by projection. Its normal part is
\[
 F=r A+p D-(q+s)C,\qquad
 A=\sin x\cos y,\quad D=\cos x\sin y,\quad C=\sin x\sin y .
\]
Every normal field $(0,0,f(x,y))$ has vanishing quadratic term. Its cross terms with the original pair are again normal, with scalar components
\[
 Xf=\sin x\,\partial_y f,\qquad Yf=\sin y\,\partial_x f .
\]
Thus the available scalar components contain $F$ and are closed under $X,Y$.

We separate its three components using the differential operator
\[
 \mathcal L=2Y^2-2X^2+XYXY-YXYX .
\]
Products act from right to left. Then
\begin{equation}\label{eq:word1}
 \mathcal LA=A,\qquad \mathcal LD=-D,\qquad\mathcal LC=0 .
\end{equation}
Here is a verification. For $u=\sin$ or $\cos$ put $\delta_u=1$ or $0$, respectively. With $s_x=\sin x$, direct differentiation gives
\[
 s_x(s_xu')'=(\delta_u-2s_x^2)u,\qquad
 (s_x(s_xu)')'=(1+3\delta_u-6s_x^2)u .
\]
On $u(x)v(y)$ the operator $XYXY$ gives the product of the first expression in $x$ and the second in $y$. For $YXYX$ interchange the variables. Subtracting and adding $2Y^2-2X^2$ gives $(\delta_u-\delta_v)u(x)v(y)$. This proves \eqref{eq:word1}. In particular
\[
 A=(\mathcal L^2+\mathcal L)F/(2r),\qquad
 D=(\mathcal L^2-\mathcal L)F/(2p).
\]
We now recover one phase on each axis using
\begin{equation}\label{eq:word2}
 \sin x=(-2Y-X^2Y+XYX)D .
\end{equation}
Indeed $YD=-\sin x\sin^2y$, $X^2YD=-2\sin^3x\cos(2y)$ and $XYXD=\cos(2x)\sin x\cos(2y)$. Interchanging variables gives $\sin y$ from $A$.

Apply this to each cyclic pair, undoing the translations and normalizations each time. For the pair $i,i+1$ the recovered $\sin x$ is proportional to $a_i(x_i)$ in the $e_{i+2}$ component. For the pair $i-1,i$ the recovered $\sin y$ is proportional to $b_i(x_i)$ in the $e_{i+1}$ component. At coordinate $x_i$ we now have $e_{i+2}a_i(x_i)$ and $e_{i+1}b_i(x_i)$ in addition to the original field. In the plane just used, for any $f\in\operatorname{span}\{\sin,\cos\}$ we therefore have a single-frequency field in $x$ with second component $f(x)$, and one in $y$ with first component $f(y)$. Here we use the linear independence of each $a_i,b_i$. Their normal components do not affect their action on normal fields. Thus the scalar operations $f(x)\partial_y$ and $f(y)\partial_x$ are available on such fields.

Starting from $\sin y$, apply $f(x)\partial_y$ and then $\cos y\,\partial_x$. This gives $f'(x)\cos^2y$. The operation $\partial_y^2$ is available as the sum of the squares of $\sin x\,\partial_y$ and $\cos x\,\partial_y$. Applying $1+\partial_y^2/4$ therefore yields $f'(x)/2$. Interchanging $x,y$ gives the other coordinate. This yields sine and cosine with the normal polarization for each axis of each plane. In particular it produces \eqref{eq:six}. Lemma~\ref{lem:six} and \cite[Theorem~2.2]{Sh} give controllability.

With at most two single frequencies there is a nonzero integer vector orthogonal to all of them. From zero the controlled strong path remains translation invariant in this direction by uniqueness. Such fields form a proper closed subspace of $\Hone$, which excludes approximate controllability.
\end{proof}

\begin{corollary}[Exact criterion for a common phase]\label{cor:phase}
For $h_i=e_{i+1}\sin x_i+e_{i+2}\sin(x_i+\theta)$, the controlled system is approximately controllable in $H^1_\sigma$ at any positive time if and only if $\sin\theta\cos\theta\ne0$.
\end{corollary}
\begin{proof}
The coefficient vectors are $(1,0)$ and $(\cos\theta,\sin\theta)$, giving sufficiency. If $\sin\theta=0$, all the fields are odd under spatial inversion. The map $u(x)\mapsto-u(-x)$ commutes with the equation, so a strong controlled trajectory from zero remains odd. If $\cos\theta=0$, in the pair calculation above take $x=x_i$, $y=x_{i+1}+\theta$. The normal part is $\cos\theta\sin(x+y)=0$. All projected quadratic interactions vanish, and the three-dimensional span is invariant under the Laplacian. Hence every controlled trajectory from zero stays in that span. In either case the reachable set fails to be dense.
\end{proof}

\begin{proposition}[Two frequencies from rest]\label{prop:two}
For purely additive noise supported on frequencies in a common plane through zero, the strong solution from zero is global almost surely. In particular this holds for any two single-frequency additive fields. This conclusion is independent of \textup{(H)}.
\end{proposition}
\begin{proof}
There is a unit normal $n$ parallel to an integer vector, by the integer frequencies (choosing any compatible rational direction in rank zero or one). The solution is invariant along $n$ by uniqueness, first for a countable dense family of translations. Write $u=v+a n$ with $v\perp n$. The planar field $v$ has divergence zero and drives both equations since $u\cdot\nabla=v\cdot\nabla$. The pressure gradient is planar. The scalar vorticity $\omega=n\cdot\operatorname{curl}v$ satisfies an advection--diffusion equation with velocity $v$ and additive coefficients $n\cdot\operatorname{curl}g_k$, with no stretching. This follows by taking the curl in the two planar variables. Taking its squared $L^2$ norm, advection integrates to zero. More precisely, with $d_k=n\cdot\operatorname{curl}g_k$ the drift equals $-2\|\nabla\omega\|_2^2+\sum_k\|d_k\|_2^2$ and the bracket rate is at most $4\|\omega\|_2^2\sum_k\|d_k\|_2^2$. Stopping, taking expectations and using the martingale maximal inequality gives for every finite $T$
\[
 \E\left[\sup_{t<T\wedge\tau}\|\omega(t)\|_2^2+
             \int_0^{T\wedge\tau}\|\nabla\omega\|_2^2\dd t\right]\le C_T.
\]
This estimate can first be taken up to bounded strong localizers. By the mean-zero Fourier identities this controls the supremum of $\|v\|_{H^1}^2$ and the integral of $\|v\|_{H^2}^2$, hence also the integral of $\|v\|_\infty^2$. The scalar $a$ solves the same advection--diffusion equation with coefficients $n\cdot g_k$. In its $H^1$ estimate the drift from advection is bounded by
\[
 2\|v\|_\infty\|\nabla a\|_2\|\Delta a\|_2
 \le\tfrac12\|\Delta a\|_2^2+2\|v\|_\infty^2\|\nabla a\|_2^2 .
\]
Use the integrating factor for $2\|v\|_\infty^2$ as in \eqref{eq:hm}, with the finite additive trace in $H^1$. This excludes blowup of either strong norm of $a$ on a finite interval. The continuation criterion proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:as}]
Fix $T>0$. Choose $r$ small enough that $Dr^2<T/2$ and the estimate for states in $\U_r(b)$ gives at least $1/2$ probability of blowup in this time. The set contains a smooth torus field. For each $x\in\Hone$, Lemmas~\ref{lem:six} and~\ref{lem:three} with \cite[Theorem~2.2]{Sh} give a deterministic controlled strong solution from $x$ reaching $\U_r(b)$ at $T/2$. Indeed the control lies in the specified finite-dimensional space, the terminal approximation is in $H^1$, and $\U_r(b)$ is open there. The path stays inside this set on some nondegenerate closed interval ending at $T/2$.

Lemma~\ref{lem:access} gives a positive lower bound on the average probability of access or earlier explosion, throughout an $L^2$ neighborhood of $x$. Using the Markov property at the individual times in that interval gives a positive lower bound on $\PP_y(\tau\le T)$ on the same neighborhood restricted to $\Hone$. The closed $H^1$ ball of radius $R$ is relatively compact in $L^2$ by Rellich's theorem. It contains its $L^2$ limits by weak compactness in $H^1$. A finite subcover gives the asserted uniform bound.

We give the tail argument in detail because conditioning on survival can bias the energy. Use
\[
 q(t)=\PP(\tau>t),\qquad m(t)=\E[\one_{\{\tau>t\}}\|u(t)\|_2^2].
\]
With first nonzero eigenvalue one, \eqref{eq:energy} implies
\begin{align}
 m(t+2)&\le e^{-4}m(t)+(G/2)q(t), \label{eq:kill1}\\
 \int_t^{t+1}\E[\one_{\{\tau>s\}}\|u(s)\|_{H^1}^2]\dd s
 &\le m(t)+Gq(t).\label{eq:kill2}
\end{align}
For the first inequality multiply the energy by $e^{2(s-t)}$ before stopping. For the second, use $\|u\|_{H^1}^2\le2\|\nabla u\|_2^2$ and discard the nonnegative terminal energy. Localize and use Fatou, dropping energy on paths killed before the indicated time. Restart at $t$ for the displayed forms.

Let $p=p_R>0$ be the uniform probability at horizon one. For each $s\in[t,t+1]$, explosion between $s$ and $s+1$ on paths still alive at $s$ has probability at least $p\PP(\tau>s,\|u(s)\|_{H^1}\le R)$. Integrating this inequality and using \eqref{eq:kill2} gives
\[
 q(t)-q(t+2)\ge
 p\big(q(t+2)-R^{-2}(m(t)+G q(t))\big).
\]
Put $\theta=p/(1+p)$ and $\lambda=2\theta/R^2$. Substitution in \eqref{eq:kill1} yields
\[
 q(t+2)+\lambda m(t+2)
 \le (1-\theta+2G\theta/R^2)q(t)
    +\lambda(1/2+e^{-4})m(t).
\]
Choose $R^2>4G+1$ before taking its associated $p_R$. Both $1-\theta+2G\theta/R^2$ and $1/2+e^{-4}$ are strictly below one, so $q+\lambda m$ contracts by a fixed factor at each two-unit step. Iterating at even integers and using monotonicity of $q$ proves \eqref{eq:exp}.
\end{proof}

\subsection{A consequence for stationary trajectories}
Here stationarity means invariance of the path law under time shifts. We take weak solutions with weakly continuous $L^2$ paths and the local energy-space regularity $L^2_{\rm loc}H^1$. Agreement means equality with the strong solution from the restart state throughout its regular interval. This consequence concerns the occurrence of singular times on a path. It is compatible with the absence of singularities at an individual prescribed time under the hypotheses of Flandoli and Romito \cite{FR}.

\begin{corollary}\label{cor:stationary}
Under the hypotheses of Theorem~\ref{th:as}, let $U$ be a stationary, adapted global weak solution with $\E\|U(0)\|_{H^1}^2<\infty$. Assume weak--strong agreement from almost every deterministic restart time, driven by the same future Brownian increments. Call a time singular if $U$ is not essentially bounded in spatial $L^4$ on any time neighborhood of it. Then
\[
 \PP\big(\|U\|_{L^\infty(0,t;L^4)}<\infty\big)
    \le C(1+\E\|U(0)\|_2^2)e^{-ct}.
\]
Almost surely a positive lower fraction of the intervals $[j,j+1]$, $j=0,1,\ldots$, contain a singular time.
\end{corollary}
\begin{proof}
Start at a deterministic time where agreement holds. The $L^4$ continuation criterion and agreement imply that essential boundedness on the next interval of length $t$ forces strong survival beyond its endpoint, since a continuous strong path unbounded near that endpoint also has unbounded essential supremum. Condition on the starting state, apply \eqref{eq:exp}, and use stationarity. The probability of no singular time on a compact interval of length $t$ is at most the same bound by a finite cover. Apply this to $[1,1+t]$ and let $t$ grow. Almost surely some block $[j+1,j+2]$, $j\ge0$, contains a singular time. Take the event of a singular time in $[1,2]$ so both endpoint neighborhoods can be read from a one-sided path. Its shifts give precisely these block events. The ergodic theorem for unit shifts gives their limiting frequency, equal to the conditional probability of this event given the invariant sigma field. On the invariant event where that conditional probability is zero, almost surely none of the countably many blocks contains a singular time. This event must therefore be null. Adding the initial block does not change the frequency.
\end{proof}

In the purely additive case the agreement assumption holds for Leray--Hopf paths satisfying the pathwise energy inequality after subtraction of the stochastic convolution, at the times when that inequality restarts. Indeed the convolution is spatially smooth under \eqref{eq:smooth}. Testing the shifted weak equation against the shifted strong solution and adding the energy inequalities gives for the difference $w$ with zero initial value
\[
 \|w(t)\|_2^2+\int_0^t\|\nabla w\|_2^2\dd s
 \le C\int_0^t(1+\|u_{\rm strong}\|_4^8)\|w\|_2^2\dd s .
\]
This follows by the same cancellation as \eqref{eq:re}, first on compact subintervals before the strong lifetime. Approximation in $C_tH^1\cap L^2_tH^2$ with time derivatives in $L^2_tL^2$ of the shifted strong field justifies the test. Gronwall gives agreement. The corollary needs no Markov selection for the global weak path.

\section{A test on the stationary distribution}\label{sec:shell}
There is a way to detect the cost of positive blowup probability on the one-time statistics. A trajectory moving to arbitrarily large norms must cross every sufficiently large shell. A bounded test function gives the time cost of those crossings without any assumed high moments.

\begin{theorem}[A lower bound on every large shell]\label{th:shell}
Let $U$ satisfy the stationarity, adaptedness, finite mean squared $H^1$ norm and agreement assumptions of Corollary~\ref{cor:stationary}, with noise as in \eqref{eq:smooth}. Suppose a strong restart with this one-time law has $\PP(\tau\le T)>0$ for some finite $T$. Then for each row of the table
\[
\begin{array}{c|c|c}
 X(u)&m&q\\ \hline
 \|u\|_{L^p},\quad 3<p<\infty &p&2p/(p-3)\\[2pt]
 \|u\|_{H^1}&2&4
\end{array}
\]
there exist $c_X,R_X>0$ such that
\begin{equation}\label{eq:shell}
 \PP\{R<X(U(0))<2R\}\ge c_X R^{-q}
 \quad(R\ge R_X),\qquad \E X(U(0))^q=\infty .
\end{equation}
The implication uses neither \textup{(H)} nor a spanning assumption. Under \textup{(H)} and any of the additive span conditions in Theorem~\ref{th:as}, the positive probability premise follows from Theorem~\ref{th:as}.
\end{theorem}

\begin{proof}
Shift an agreement time to zero and denote the strong restart by $u$. On a finite lifetime $X(u)$ is unbounded near $\tau$. For $L^p$ this follows as in Section~\ref{sec:results}, since the nonlinear term of the $H^1$ estimate satisfies
\[
 C\|u\|_p\|\nabla u\|_{2p/(p-2)}\|\Delta u\|_2
 \le\eps\|u\|_{H^2}^2+C_{\eps,p}(1+\|u\|_p^{2p/(p-3)})\|u\|_{H^1}^2.
\]
For $p>6$ use this calculation starting at any positive time before $\tau$. Positive-time smoothness also shows that $X(U(0))$ is finite almost surely. Indeed by stationarity $\PP(X(U(0))=\infty)\le\PP(\tau\le s)$ for every $s>0$, and $\tau>0$ almost surely.

On compact intervals of positive times before $\tau$ write $Y=X(u)^m$. We claim that its drift $b$ and martingale part $M$ satisfy
\begin{equation}\label{eq:gen}
 b\le C(1+X^{m+q}),\qquad
 \mathrm d[M]_t\le C(1+X^{2m})\dd t .
\end{equation}
For $H^1$ the displayed nonlinear bound with $p=6$ and $\|u\|_6\le C\|u\|_{H^1}$, together with the commutator estimate of Section~\ref{sec:results}, gives the claim.

Consider $X=\|u\|_p$. Set $D_p=\int_{\T^3}|u|^{p-2}|\nabla u|^2$. Apply It\^o's formula to $\int |u|^p$, first on smooth stopped intervals. For instance, localize in $H^4$ away from time zero. Both drift and diffusion are then locally bounded in $H^2$ and $\ell^2(H^2)$, respectively, and the functional is $C^2$ on $H^2$ by the embedding into $L^\infty$. The Laplacian contributes at most $-pD_p$. Advection integrates to zero. The pressure $\pi$ satisfies
\[
 \|\pi\|_p\le C_p\|u\|_{2p}^2
 \le C_p X^{1/2}\|u\|_{3p}^{3/2},\qquad
 \|u\|_{3p}^{p/2}\le C_p(D_p^{1/2}+X^{p/2}),
\]
by the pressure multiplier and the Sobolev inequality applied to $|u|^{p/2}$. Integrating the pressure term by parts bounds its absolute value by
\begin{align*}
 C_p D_p^{1/2}X^{(p-2)/2}\|\pi\|_p
 &\le C_p\left(D_p^{(1+3/p)/2}X^{(p-1)/2}
                     +D_p^{1/2}X^{(p+2)/2}\right)\\
 &\le \eps D_p+C_{\eps,p}(1+X^{p+2p/(p-3)}).
\end{align*}

We detail the projection in the transport correction. For each $j$ put $T_j=\xi_j\cdot\nabla$, $Q=1-\Pj$ and $S_j u=-Q((D\xi_j)u)$. The bracket $T_j u-(D\xi_j)u$ is solenoidal, so $A_j u=T_j u+S_j u$. With $c_j=\|\xi_j\|_{C^2}$ we have $\|S_j u\|_p\le C_p c_j X$. On solenoidal fields
\[
 A_j^2u=T_j^2u+T_j S_j u+S_j A_j u .
\]
The last two terms together can be written as $\divg K_j+f_j$, where
$\|K_j\|_p+\|f_j\|_p\le C_p c_j^2 X$.
For $T_j S_j u$ this uses $\divg\xi_j=0$. For $S_j A_j u$ use
\[
 (D\xi_j)A_j u=T_j((D\xi_j)u)-(T_j D\xi_j)u+(D\xi_j)S_j u
\]
and commute $Q$ through the divergence, applying it to each vector column.

Writing $\varphi(v)=|v|^p$, the integral of
$\varphi'(u)T_j^2u+\varphi''(u)[T_j u,T_j u]$ vanishes by integration by parts. The remaining correction terms, integrated in space, have absolute value at most
\[
 C_p c_j^2\big(D_p^{1/2}X^{p/2}+X^p\big).
\]
Indeed the divergence pairs with $\nabla\varphi'(u)$ and the mixed Hessian term has one derivative on $u$ and one $S_j u$ factor. Both are bounded by weighted Cauchy--Schwarz and H\"older. The undifferentiated terms use $\|S_j u\|_p$ and $\|f_j\|_p$. The $T_j$ contribution to the martingale vanishes after spatial integration. The remaining coefficient is bounded by $C_p c_j X^p$. The additive noise contributes at most $C_p(1+X^p)$ to the drift and $C_p(1+X^{2p})$ to the bracket rate by \eqref{eq:smooth}. Sum first and absorb a small multiple of $D_p$. This proves \eqref{eq:gen}.

Choose $0<s<T$ with $\alpha=\PP(s<\tau\le T)>0$. On survival to $s$ consider a smooth increasing cutoff $\chi(Y/R^m)$ equal to zero for $Y\le R^m$ and one for $Y\ge (2R)^m$. Stop at the first time $X\ge2R$ from $s$, or at $T$ if earlier. This stopping time precedes any explosion on $(s,T]$ by continuation. The terminal cutoff equals one on $\{s<\tau\le T\}$. For $R\ge1$, its drift is bounded above by $C R^q\one_{\{R<X<2R\}}$ by \eqref{eq:gen}. The bracket rate is bounded independently of $R$. For the drift estimate, the nonnegative derivative contributes at most $C R^{-m}(1+(2R)^{m+q})$ on the shell. The second derivative term is bounded by $CR^{-2m}(1+(2R)^{2m})$ there. Both vanish outside the shell. Taking expectations with localizers, using bounded convergence for the cutoff and enlarging the time integral to the entire interval by agreement gives
\[
 \alpha\le
 \E[\one_{\{s<\tau\}}\chi(Y(s)/R^m)]
   + C R^q\int_s^T \PP(R<X(U(t))<2R)\dd t .
\]
The first term tends to zero by dominated convergence. Using stationarity and letting $s\downarrow0$ gives the quantitative bound
\begin{equation}\label{eq:rate}
 \PP(\tau\le T)\le C T\liminf_{R\to\infty}R^q\PP(R<X(U(0))<2R).
\end{equation}
The constant is independent of $T$. This proves the first assertion of \eqref{eq:shell}. Summing over disjoint dyadic shells gives the infinite moment.
\end{proof}

\begin{corollary}[Counting singular times]
In the stationary setting of Theorem~\ref{th:shell}, put $L_X=\liminf_{R\to\infty}R^q\PP(R<X(U(0))<2R)$. With no assumption of positive explosion probability, the expected number of singular times in $(0,T)$ is at most $2CT L_X$ with the constant of \eqref{eq:rate}. Thus $L_X=0$ rules out singular times almost surely and finite $L_X$ implies their local finiteness.
\end{corollary}
\begin{proof}
A singular time in the interior of a length-$h$ interval forces the essential supremum of the $L^4$ norm there to be infinite. By stationarity and agreement its probability is at most $\PP(\tau\le h)$, bounded by \eqref{eq:rate} (trivially if this probability is zero). Cover $(0,T)$ by the $n-1$ open intervals $(jT/n,(j+2)T/n)$ for $0\le j\le n-2$. The expected number meeting the singular set is at most $2CT L_X$. Any finite collection of distinct singular times requires at least that many intervals as $n\to\infty$. Apply Fatou's lemma. Measurability follows by covering compact rational subintervals with finitely many open rational intervals having finite essential supremum. The singular set meets an open interval exactly when it meets some compact rational subinterval. The existence of at least $k$ distinct points can be tested using $k$ disjoint open rational intervals.
\end{proof}

\paragraph{Scope.}
Theorems~\ref{th:rough}, \ref{th:main} and \ref{th:as} assume \textup{(H)}. With transport alone zero remains a solution. The common open set conclusion allows the noise to depend on the datum and gives no positive lower bound uniform over noises. Theorem~\ref{th:rough} covers power-law spatial increments with positive exponent for the finite-variance noise of \eqref{eq:class}. It leaves open the case of distributional transport requiring renormalization. The almost sure conclusion with additive forcing and the stationary results use the smooth setting.

\paragraph{Methodology.}
OpenAI's ChatGPT (Codex) was used for literature searches, development of the arguments, drafting and repeated checks. The text is primarily AI-generated. Human checking and understanding covered parts of the work. The accompanying Python scripts use exact arithmetic to check finite algebraic identities, including the ordered operator products in Section~\ref{sec:support} and the exponents in the rough comparison. These tests do not verify the analytic arguments. No formal verification is claimed.

\end{document}